\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,microtype,enumitem}
\usepackage[letterpaper,textwidth=6in,textheight=9in,hcentering,headsep=14pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdftitle={Addendum to Average Distortion of Commensurators},
 pdfauthor={Nir Lazarovich, Suraj Krishna M S, Mahan Mj}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\newtheorem{theoremA}{Theorem}

\crefname{theoremA}{Theorem}{Theorems}
\Crefname{theoremA}{Theorem}{Theorems}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\bd}{\partial G}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\gp}[3]{\langle #1,#2\rangle_{#3}}
\newcommand{\Dgp}[3]{\langle #1,#2\rangle^{d_*}_{#3}}
\newcommand{\core}{\operatorname{core}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\E}{\mathcal E}
\newcommand{\K}{\overline{\mathcal M}}
\newcommand{\T}{\mathcal T}
\newcommand{\crat}{\mathcal C}
\numberwithin{equation}{section}
\begin{document}
\title[Addendum to Average Distortion of Commensurators]{Addendum to Average Distortion of Commensurators}
\author{Nir Lazarovich}
\address{Department of Mathematics, Technion, Haifa 32000, Israel}
\email{lazarovich@technion.ac.il}
\author{Suraj Krishna M S}
\address{Department of Mathematics, Ashoka University, Rai, Sonipat, Haryana 131029, India}
\email{suraj.meda@ashoka.edu.in}
\author{Mahan Mj}
\address{School of Mathematics, Tata Institute of Fundamental Research, Mumbai 400005, India}
\email{mahan@math.tifr.res.in}
\email{mahan.mj@gmail.com}
\date{}
\begin{abstract}
We resolve Conjecture~1.1 of \emph{Average distortion of commensurators
of hyperbolic groups} by the authors. Every commensuration of a geometrically rigid
hyperbolic group admits an equivariant bi-Lipschitz bijection with
uniform bi-Lipschitz constant. Further, there is a single left invariant
hyperbolic metric for which these bijections are rough isometries with
uniform additive constant. We also show that every injective homomorphism
of a finite index subgroup into the group has finite index image.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:statements}

The aim of this paper is to resolve \cite[Conjecture~1.1]{LKM}.
Recall that a hyperbolic group $G$ is \emph{geometrically rigid} if it
is one-ended and $\partial G$ does not contain a cut pair.

Let $H,H'$ be finite index subgroups of $G$ and let
$\phi:H\to H'$ be an isomorphism. Fix a word metric $d$ on $G$.
It is easy to construct a $\phi$-equivariant quasi-isometry
$\Phi:G\to G$. Indeed, choose the values of $\Phi$ on representatives
of $H\backslash G$ arbitrarily and extend equivariantly. Since both
$H$ and $H'$ have finite index in $G$, any such map is a quasi-isometry. We call $\phi$ a
\emph{commensuration} of $G$, identifying two such isomorphisms if
they agree on a common finite index subgroup.
The question in \cite[Conjecture~1.1]{LKM} is whether, for $G$
geometrically rigid, we can choose $\Phi$ so that the quasi-isometry
constants are \emph{independent of $\phi$}.

Let us recall the result of \cite{LKM} in the case of the Cayley graph
$X=\operatorname{Cay}(G,S)$, where $S$ is a finite symmetric generating
set not containing $1$. Let $F:G\to G$ be equivariant with respect
to a homomorphism defined on a finite index subgroup $K$. Put
\begin{equation}\label{eq:average}
 \mathcal A_K(F)=\frac1{[G:K]}\sum_{Kx\in K\backslash G}
                   \sum_{s\in S}d(Fx,F(xs)).
\end{equation}
Thus, up to the fixed factor $|S|$, this is the average distortion of
$F$ in the terminology of \cite{LKM}, where we map edges to geodesics.
We count ordered edges throughout, so that the action on edges is free
even in the presence of involutions.

For $G$ residually finite and geometrically rigid, \cite[Theorem~A]{LKM}
gives a uniform upper bound on \eqref{eq:average} for a suitable $F$,
after replacing $H$ by $K=H\cap\dot G$, where $\dot G$ is a fixed
finite index subgroup of $G$. We would like to bound the length of
the image of \emph{each} edge and to retain equivariance with respect
to $H$. We will also dispense with the assumption of residual finiteness.

For a left invariant metric $\rho$ put
$\ell_\rho(g)=\lim_{n\to\infty}\rho(1,g^n)/n$. Our main theorem is
the following.

\begin{theoremA}\label{thm:main}
Let $G$ be a geometrically rigid hyperbolic group with word metric $d$.
There exist a left invariant hyperbolic metric $d_*$ on $G$,
quasi-isometric to $d$ by the identity, and a constant $C\ge1$ with
the following property. Let $H\le G$ be a finite index subgroup and
$\phi:H\to G$ an injective homomorphism. Then $[G:\phi(H)]<\infty$
and there exists a $\phi$-equivariant bijection $\Phi:G\to G$ such
that for all $x,y\in G$,
\begin{align}
 C^{-1}d(x,y)&\le d(\Phi(x),\Phi(y))\le C d(x,y),\label{eq:bilip}\\
 \abs{d_*(\Phi(x),\Phi(y))-d_*(x,y)}&\le C.\label{eq:rough}
\end{align}
Moreover, $\ell_{d_*}(\phi(g))=\ell_{d_*}(g)$ for every $g\in H$.
\end{theoremA}

In particular, taking $\phi$ to be an isomorphism between finite index
subgroups gives \cite[Conjecture~1.1]{LKM}. The assertion about the
index of the image says that $G$ is \emph{commensurably co-Hopfian}.
For examples illustrating the necessity of additional hypotheses on a
one-ended hyperbolic group, see Stark--Woodhouse \cite{SW}.

\begin{corollary}\label{cor:graph}
Let $X$ be a connected graph on which $G$ acts freely and cocompactly.
The metric conclusions of \cref{thm:main} hold on $X^0$, with $d_X$
in place of $d$ and a $G$-invariant metric in place of $d_*$.
In particular, there is a $\phi$-equivariant cellular map of $X$ such that
\[
                  \sup_{e\in E(X)}\ell(\Phi(e))\le C_X.
\]
\end{corollary}
\begin{proof}
Identify $X^0$ with $G\times I$ using finitely many orbit representatives.
Use $(g,i)\mapsto(\Phi(g),i)$ and the metric
$d_*^X((g,i),(h,j))=d_*(g,h)+\one_{\{i\ne j\}}$.
The projection to $G$ is a quasi-isometry and nonzero graph distances
are at least one. Applying the resulting upper bound to the map and its
inverse gives the bi-Lipschitz estimate. Extend over edges by geodesics
equivariantly.
\end{proof}

\begin{corollary}\label{cor:lifts}
For $g\in G$ and any positive integer $m$ with $g^m\in H$,
\begin{equation}\label{eq:pointwise}
 C^{-1}\ell_d(g)\le \frac{\ell_d(\phi(g^m))}{m}\le C\ell_d(g).
\end{equation}
\end{corollary}
\begin{proof}
Apply \eqref{eq:bilip} to $1,g^{mn}$, divide by $mn$ and let
$n\to\infty$, using equivariance.
\end{proof}
In particular the estimate holds separately for each lift, by applying
it to each conjugate of $g$ with its own lifting index.

\subsection{Outline of the proof}
We separate the proof into three parts. The first concerns only
commensurations. We make the following hypothesis for a fixed $A$.
\begin{equation}\label{eq:A}
\begin{gathered}
\text{For each isomorphism $\phi:H\to H'$ between finite index subgroups}\\
\text{there exist a finite index subgroup $K\le H$ and a
$\phi|_K$-equivariant}\\
\text{map $F:G\to G$ such that $\mathcal A_K(F)\le A$.}
\end{gathered}
\end{equation}
\begin{theoremA}\label{thm:upgrade}
Let $G$ be a one-ended hyperbolic group satisfying \eqref{eq:A}.
Then the conclusions of \cref{thm:main} hold for all isomorphisms
between finite index subgroups of $G$.
\end{theoremA}

In particular, $\Phi$ is equivariant for the original subgroup $H$,
even when $K$ is a proper subgroup of $H$.
The point of \cref{thm:upgrade} is that the bound in \eqref{eq:A}
is an $L^1$ bound, whereas \eqref{eq:bilip} gives an $L^\infty$
bound. The maps realizing the two bounds may be quite different.
We first determine what an $L^1$ bound on edges says about a
long geodesic. If the image of the geodesic backtracks at a vertex,
we obtain a whole family of directions in the boundary witnessing
the backtracking. Counting these directions gives an average bound
on the \emph{largest} backtracking at a vertex (\cref{sec:angular}).

We now average the pullback of $d$ over the cosets of $K$. The preceding
estimate says precisely that the resulting metrics are uniformly almost
additive along word geodesics. In \cref{sec:entropy} we minimize the
exponential growth rate over the closed convex hull of these metrics.
The equality case in the Manhattan curve theorem of Cantrell--Tanaka
allows us to recover information about each summand of an average.
In particular every commensuration preserves the stable lengths of the
minimizing metric. In \cref{sec:rough} we recover distances from these
lengths, up to a uniform additive error, and use Hall's theorem to
obtain a bijection. This completes the proof of \cref{thm:upgrade}.

For residually finite geometrically rigid groups the preceding argument
and \cite[Theorem~A]{LKM} already suffice to prove the conjecture.
In the second part of the paper we prove the following strengthening
of the upper bound in \cite{LKM}.

\begin{theoremA}\label{thm:average}
For a geometrically rigid hyperbolic group $G$, there are $p>1$
and $A_p<\infty$ such that every injection $\phi:H\to G$ with
$[G:H]<\infty$ admits a $\phi$-equivariant map $F:G\to G$ satisfying
\begin{equation}\label{eq:moment}
 \frac1{[G:H]}\sum_{Hx\in H\backslash G}\sum_{s\in S}
 d(Fx,F(xs))^p\le A_p .
\end{equation}
In particular $\mathcal A_H(F)$ is uniformly bounded.
\end{theoremA}

The proof in \cref{sec:colour,sec:average} uses a rational
bicombing. Thresholding its coefficients gives a family of cochains
with values in $\F_2$. We need a local version of the coboundary
inequality of \cite{LKM}, since a change of the representative on a
single orbit can affect several vertices in a ball. Keeping track of
the multiplicities in this inequality gives the exponent $p>1$.

H\"older's inequality applied to \eqref{eq:moment} gives \eqref{eq:A}
with $K=H$. Thus \cref{thm:upgrade,thm:average} together resolve the
conjecture. There remains a distinction between the hypotheses of
\cite[Theorem~A]{LKM} and those of \cite[Conjecture~1.1]{LKM}.
In the former, the homomorphism is only assumed to be injective.
The extra integrability in \cref{thm:average} will be used to deal
with precisely this distinction.

\begin{theoremA}\label{thm:sn}
Let $G$ be a non-elementary hyperbolic group for which \eqref{eq:moment}
holds uniformly for all injections from finite index subgroups, for
some $p>1$. Every such injection has finite index image.
\end{theoremA}

We prove \cref{thm:sn} in \cref{sec:injection}. Suppose that the image
has infinite index. We successively lift a random walk through the
injection and insert a group element at a randomly chosen position at
each stage. The position of the insertion can be recovered, up to a
bounded number of choices, from the resulting group element with
probability bounded away from zero. Thus each insertion contributes
an unbounded amount of information as the length of the walk tends to
infinity, while its expected cost in word length remains bounded.
This contradicts the exponential upper bound on the growth of $G$.

\begin{proof}[Proof of \cref{thm:main} assuming \cref{thm:upgrade,thm:average,thm:sn}]
By \cref{thm:average,thm:sn}, $\phi(H)$ has finite index in $G$.
We may therefore apply \cref{thm:upgrade} to $\phi:H\to\phi(H)$,
using the first moment consequence of \cref{thm:average}.
\end{proof}

\subsection{Notation and preliminaries}
We use standard hyperbolic geometry as in~\cite{KBH}. Gromov products
are denoted by $\gp uvx$ and extended to the boundary by one fixed
isometry-invariant convention. Errors from boundary limits are bounded by a
multiple of the hyperbolicity constant. The notation $\lesssim$ permits
a uniform multiplicative constant. A subscript records extra dependence.
We use that the boundary of a one-ended hyperbolic group is a compact,
connected, locally path connected space without cut points. In the
geometrically rigid case it has no local cut points and no finite
separating set, by Bowditch's theory~\cite{Bow}, as recorded in
\cite[Theorem~3.1]{BL}. We will only use the absence of local cut points in the proof of
the local coboundary inequality.

We also use nonamenability in the form of positive edge expansion.
For a connected free cocompact graph this follows directly by taking
a free subgroup of rank two in $G$ and using its basis on the right
in each copy of $G$ in $G\times I$. This gives a forest of regular
trees of degree four. Each forest edge can be replaced equivariantly
by a path of bounded length, with bounded overlap, so the edge
isoperimetric inequality passes to the given graph.

\section{From average distortion to a bound on Gromov products}\label{sec:angular}

In this section and the next two we assume that $G$ is one-ended and
satisfies \eqref{eq:A}. Let us explain the difficulty in using the
average bound directly. If $x$ belongs to a word geodesic $[u,v]$,
the defect in additivity of the pullback distance at $x$ is
\[
 d(Fu,Fx)+d(Fx,Fv)-d(Fu,Fv)=2\gp{Fu}{Fv}{Fx}.
\]
Summing the lengths of the images of edges gives a bound which grows
with $d(u,v)$. We need a bound on the average of the right hand side
which is independent of the length of the segment. We first consider
the analogous question for ideal endpoints.

Fix a map $F$ from~\eqref{eq:A} and write $J=\phi(K)$. The map $F$ is a
quasi-isometry. Indeed, on $K$ it agrees with an isomorphism onto $J$
followed by a bounded change, and both subgroups have finite index.
On each coset $Kt$ the distances $d(F(kt),F(k))$ are constant in $k$.
Its quasi-isometry constants may depend on $F$. Write $f=\partial\phi:\bd\to\bd$ for the induced boundary
homeomorphism. Indeed, any two representatives agree up to bounded
distance by equivariance on a common finite index subgroup. For $R$ sufficiently
large and fixed, set
\[
 B_R(x)=\sup\{\gp{f\xi}{f\eta}{Fx}:
      \xi,\eta\in\bd,\ \xi\ne\eta,\ \gp{\xi}{\eta}x\le R\}.
\]
Each $B_R$ is finite and $K$-invariant. We need a bound independent of
the quasi-isometry constants of $F$.

\begin{proposition}\label{prop:angular}
For every fixed large $R$,
\begin{equation}\label{eq:angular}
 \sum_{Kx\in K\backslash G} B_R(x)
       \ \lesssim_R\ [G:K]\big(1+\mathcal A_K(F)\big).
\end{equation}
\end{proposition}

The order of the two operations in \cref{prop:angular} is important.
We first take the supremum over pairs of directions at $x$ and then
average over $x$. The pair realizing a large product may vary with $x$.

\subsection{Two observations on the boundary}
Choose visual metrics $\sigma_x$ on the compactification $G\cup\bd$,
by translating a metric at $1$. For some $a>0$ and uniform $c\ge1$,
\begin{equation}\label{eq:visual}
 c^{-1}e^{-a\gp uvx}\le \sigma_x(u,v)\le c e^{-a\gp uvx}
 \qquad(u\ne v).
\end{equation}
One may use the chain metrization of the exponential of the negative
Gromov product with zero diagonal, choosing $a$ small. The same
construction works with the vertices included.

\begin{lemma}[Avoiding a direction]\label{lem:avoid}
Given $\epsilon>0$ there is $\epsilon'>0$ such that for $w\in G\cup\bd$,
any two boundary points at $\sigma_1$-distance at least $\epsilon$ from
$w$ lie in one connected open subset $U$ of $\bd$ whose closure has
distance at least $\epsilon'$ from $w$. The same holds at any base vertex.
\end{lemma}
\begin{proof}
Otherwise take a convergent sequence of counterexamples with required
clearances tending to zero. The two limiting points are distinct from
the limiting obstacle $w_\infty$. They can be joined by a path in
$\bd\setminus\{w_\infty\}$, also when $w_\infty$ is a vertex. Cover the
path by finitely many connected open sets with closures avoiding
$w_\infty$, each meeting the path. Their union is connected, contains
both varying endpoints eventually, and retains positive clearance,
a contradiction.
\end{proof}

\begin{lemma}[Measure on a continuum]\label{lem:mass}
If a compact connected subset $E$ of $(\bd,\sigma_x)$ has diameter at
least $b>0$, it carries a probability measure $\mu$ satisfying
$\mu(A)\le \diam_{\sigma_x}(A)/b$ for every Borel subset $A$ of $E$.
\end{lemma}
\begin{proof}
Distance from an endpoint of a diameter maps $E$ onto an interval
of length at least $b$ and is $1$-Lipschitz. Lift normalized Lebesgue
measure on that interval by taking a weak limit of uniform measures on
choices of preimages of equally spaced points. The image of $A$ is
contained in an interval of length at most $\diam_{\sigma_x}(A)$.
\end{proof}

\subsection{Counting incidences}
Suppose that two rays from $x$ separate within bounded distance of $x$,
whereas the rays from $Fx$ towards the image endpoints fellow travel
for a long time. We count the vertices $y$ along this common initial
part. The main issue is to bound the number of vertices $x$ which can
give rise to the same $y$.

\begin{proof}[Proof of \cref{prop:angular}]
Call $(x,y)\in G^2$ incident if there are $\xi,\eta$ as in the definition
of $B_R(x)$ with
\begin{equation}\label{eq:incidence}
 \gp{Fx}{f\xi}y\le c_1,\qquad \gp{Fx}{f\eta}y\le c_1.
\end{equation}
Here $c_1$ is a fixed large hyperbolicity constant. For each such pair
of endpoints, take successive vertices $y$ on a ray from $Fx$ to $f\xi$
up to time $\gp{f\xi}{f\eta}{Fx}-O(1)$. Fellow travelling gives
\eqref{eq:incidence}. Thus
\begin{equation}\label{eq:Binc}
 B_R(x)\le O(1)+\#\{y:(x,y)\text{ incident}\}.
\end{equation}

Fix $y$. For an oriented Cayley edge $e=(u,v)$ put
\[
 w_y(e)=\exp\big(-a\gp{Fu}{Fv}y\big).
\]
Choose $p>1$ so large that $\sum_{g\in G} e^{-pa|g|}<\infty$.
We claim that
\begin{equation}\label{eq:fixedy}
 \#\{x:(x,y)\text{ incident}\}\ \lesssim_R\ \sum_{e}w_y(e)^p .
\end{equation}

Indeed, fix any auxiliary source vertex $o$, the same for all $x$.
For an incident $(x,y)$, apply \cref{lem:avoid} at $y$ with obstacle
$Fx$, using \eqref{eq:incidence} and \eqref{eq:visual}. Pull back
$\overline U$ by $f$. The resulting continuum $E$ contains $\xi,\eta$,
so has $\sigma_x$-diameter at least $b=c^{-1}e^{-aR}$, and
\[
 \sigma_y(Fx,f\zeta)\ge c_2>0\qquad (\zeta\in E).
\]
Give $E$ the measure of \cref{lem:mass}. Remove from $E$ a
$\sigma_x$-ball of radius $b/8$ about $o$, leaving mass at least $3/4$.
For each remaining $\zeta$ we have $\gp o{\zeta}x\le M(R)$.
On a geodesic ray $x=x_0,x_1,\ldots$ to $\zeta$, let
$e_i=(x_i,x_{i+1})$. Thin triangles and the product bound imply
\begin{equation}\label{eq:forward}
 d(x,[o,x_i])\le M'(R)\qquad(i\ge 0)
\end{equation}
for any choice of these segments. Since $Fx_i\to f\zeta$, the triangle
inequality in $\sigma_y$ and a geometric series give
\begin{equation}\label{eq:ray}
 1\lesssim\sum_{i\ge0} w_y(e_i)
 \lesssim_{p,a}
 \left(\sum_{i\ge0}e^{ai/2} w_y(e_i)^p\right)^{1/p}.
\end{equation}
Here we have used $\sigma_y(Fu,Fv)\lesssim w_y(e)$.
Indeed, for the second inequality in \eqref{eq:ray} one can simply
bound $e^{ai/2}w_y(e_i)^p$ by its sum over $i$ and sum the resulting
geometric series.

The set of endpoints of rays from $x$ passing through $u$ at time $i$
is closed and has $\sigma_x$-diameter $\lesssim e^{-ai}$. Raise
\eqref{eq:ray} to the power $p$ and integrate. We may sum over all
possible edges of the rays using these closed shadows, so no measurable
choice of ray is required. The measure bound gives
\begin{equation}\label{eq:charged}
 1\ \lesssim_R\
 \sum_{\substack{e=(u,v)\\ d(x,[o,u])\le M'(R)}}
   e^{-a d(x,u)/2} w_y(e)^p .
\end{equation}
For each fixed $u$ the sum of $e^{-a d(x,u)/2}$ over the indicated
$x$ is bounded uniformly. In fact these vertices are in a fixed-width
tube about a single segment ending at $u$, with boundedly many at
each distance from $u$. This is the reason for discarding the small
ball about $o$. Summing \eqref{eq:charged} proves \eqref{eq:fixedy}.

Finally, $\gp{Fu}{Fv}y=d(y,[Fu,Fv])+O(1)$ for any choice of a
geodesic from $Fu$ to $Fv$. Summing first over its vertices gives
\[
 \sum_y w_y(e)^p\lesssim
      \big(1+d(Fu,Fv)\big)\sum_{g\in G}e^{-pa|g|}.
\]
All incidences are invariant under $(x,y)\mapsto(kx,\phi(k)y)$.
Both coordinate actions are free. Consequently summing
\eqref{eq:fixedy} over $Jy\in J\backslash G$ counts the same incident
pairs as first taking $x$ modulo $K$ and then all $y$ in \eqref{eq:Binc}.
On the right the same change of representatives gives
$\sum_{Ke}\sum_y w_y(e)^p$. This proves \eqref{eq:angular}, without
using equality of the two indices.
\end{proof}

\subsection{Almost additivity of the averaged pullback}
If $P$ is a left invariant metric on $G$, define its average pullback by
\begin{equation}\label{eq:transfer}
   F^\sharp P(u,v)=\frac1{[G:K]}
     \sum_{Kt\in K\backslash G} P(F(tu),F(tv)).
\end{equation}
This is a left invariant pseudometric. Left multiplication on $u,v$
permutes the cosets by right multiplication. The discrete metric
$\iota(u,v)=\one_{\{u\ne v\}}$ will remove any zero distances.

\begin{corollary}\label{cor:bbt}
The metrics $\rho_F=\iota+F^\sharp d$ obtained from \eqref{eq:A} satisfy,
for fixed $L,B$,
\begin{align}
  \iota(u,v)\le\rho_F(u,v)&\le Ld(u,v), \label{eq:L}\\
  \rho_F(u,x)+\rho_F(x,v)&\le\rho_F(u,v)+B
            \qquad(x\in [u,v]). \label{eq:BBT}
\end{align}
Here and below segments in $X$ refer to $d$, and the points tested
on them are vertices.
\end{corollary}
\begin{proof}
The edge average gives \eqref{eq:L} by summing along a word geodesic.
To prove \eqref{eq:BBT}, suppose $x$ is far from both endpoints,
since otherwise \eqref{eq:L} and the triangle inequality suffice.

At $u$ choose two points $\alpha_1,\alpha_2\in\bd$ whose mutual
Gromov product at $u$ and whose products with $v$ at $u$ are bounded.
One can take two members of the $u$-translate of a fixed triple, since
at most one member can have large product with $v$. Choose $\beta_1,\beta_2$
at $v$ in the same way. For a uniform $R$ all four
$\gp{\alpha_i}{\beta_j}x$ are at most $R$. Indeed the rays continuing
the segment outwards at its ends have bounded cancellation there.
More explicitly, $\gp{\alpha_i}u x\ge d(x,u)-O(1)$ and
$\gp{\beta_j}v x\ge d(x,v)-O(1)$, whereas $\gp uvx=0$.
Increase $R$ to include the mutual products at $u,v$.

Put $z=Fx$, $q=Fu$, $r=Fv$ and $T=\gp qrz$.
Since $\gp{f\alpha_1}{f\alpha_2}q\le B_R(u)$, for some $i$,
$\gp{f\alpha_i}zq\le B_R(u)+O(1)$. Hence
\[
 \gp{f\alpha_i}qz\ge d(z,q)-B_R(u)-O(1)\ge T-B_R(u)-O(1).
\]
The analogous choice of $j$ gives
$\gp{f\beta_j}rz\ge T-B_R(v)-O(1)$.
Twice applying the hyperbolicity inequality yields
\[
 T\le B_R(u)+B_R(v)+\gp{f\alpha_i}{f\beta_j}z+O(1)
   \le B_R(u)+B_R(v)+B_R(x)+O(1).
\]
Apply this estimate to every $t[u,v]$ and average over $Kt$.
Each of the three averages is bounded by \cref{prop:angular}.
The discrete summand adds at most one to the triangle defect.
\end{proof}

\section{Stable lengths of individual lifts}\label{sec:entropy}

The averaging in \eqref{eq:transfer} gives a left invariant metric
after adding $\iota$. However, we are interested in the distortion of
each individual lift. We will see that for a metric minimizing the
growth rate, equality in a convexity inequality forces each summand in
a certain average to have the same stable length function.

\subsection{Compactness and continuity of the growth rate}
Choose one pair $(K,F)$ allowed by \eqref{eq:A} for each isomorphism
between finite index subgroups. Denote by $\mathcal M$ the convex hull
of the corresponding $\rho_F$ and by $\K$ its closure in the topology
of pointwise convergence on $G\times G$. By \eqref{eq:L} this closure
is a closed subset of the countable product of compact intervals
$\prod_{u,v\in G}[\iota(u,v),Ld(u,v)]$. It is thus compact and
metrizable. Left invariance and the triangle inequality pass to limits,
and the lower bound by $\iota$ separates points. Every member satisfies \eqref{eq:L}--\eqref{eq:BBT}.
For a metric or pseudometric $P$ put
\[
 \Ent(P)=\inf\{s>0:\ \sum_{g\in G}e^{-sP(1,g)}<\infty\}.
\]
A bounded additive change preserves this number. For left invariant
metrics one can equivalently sum over any finite index subgroup,
using finitely many right translates and the triangle inequality.

\begin{lemma}\label{lem:compact}
Every member of $\K$ is hyperbolic, and there are uniform constants
$c>0,C\ge0$ such that $P(u,v)\ge c d(u,v)-C$ for all $P\in\K$.
Entropy is continuous on $\K$. In fact $P_n\to P$ in $\K$ implies,
for every $\epsilon>0$, that for all sufficiently large $n$,
\begin{equation}\label{eq:continuity}
 (1-\epsilon)P-C_\epsilon\le P_n\le(1+\epsilon)P+C_\epsilon
 \quad\text{on }G\times G.
\end{equation}
\end{lemma}
\begin{proof}
First, every metric in $\mathcal M$ has entropy at most
$h_d=\Ent(d)$. For $s>h_d$, each term in the finite averages
has summable exponential since $g\mapsto F(tg)$ has bounded
multiplicity (at most $[G:K]$). Jensen's inequality gives the assertion.

We next prove uniform properness. The point is that a ray of bounded
length in a limiting metric would give, by ping-pong, arbitrarily many
free semigroup generators of bounded length. This would contradict the
upper bound on entropy just obtained.

Indeed, if uniform properness fails, take $P_n$ in the finite
convex hull and $g_n$ escaping word balls with $P_n(1,g_n)\le M$.
It suffices to work in $\mathcal M$ by pointwise approximation
on the single pair $(1,g_n)$. After passing to a subsequence,
$P_n\to P\in\K$ and segments $[1,g_n]$ converge to a ray with vertices
$u_i$ and endpoint $\xi$. By \eqref{eq:BBT}, $P(1,u_i)\le M+B$
for every $i$.

Pass to a subsequence on the ray such that
$u_i^{-1}\to\eta\in\bd$ and $u_i^{-1}\xi\to\zeta\in\bd$.
There exists $b\in G$ with $b\xi\notin\{\eta,\zeta\}$ by
non-elementarity. Choose a closed neighborhood $U$ of $\xi$ in
$\bd$ such that $bU$ misses both points. The convergence action gives
$u_i bU\to\{\xi\}$ uniformly, and $\xi\notin u_i bU$ eventually since
$u_i^{-1}\xi\to\zeta$. A further subsequence therefore has these compact
sets pairwise disjoint in the interior of $U$. The maps $u_i b$ generate
a free semigroup by ping-pong. All have $P$-length at most
$M+B+L|b|$. For any fixed $k$ of them the $P_n$-lengths are eventually
at most $M+B+L|b|+1$. Words of length $j$ in these $k$ generators give
\[
 h_d\ \ge\ \Ent(P_n)\ \ge\ \frac{\log k}{M+B+L|b|+1}.
\]
Arbitrarily large $k$ give a contradiction.

Choose $r$ so that every word segment of length $r$ has $P$-length
at least $B+1$, uniformly on $\K$. Subdivide a word geodesic into
length-$r$ blocks and a possible remainder. The loss in
\eqref{eq:BBT} is at most $B$ per cut, giving the claimed linear
lower bound. To see hyperbolicity, let $p$ be the point of $[o,u]$
at word distance $\lfloor\gp uvo\rfloor$ from $o$. It is uniformly
close to $[o,v]$ and $[u,v]$. Equations \eqref{eq:L}--\eqref{eq:BBT}
applied to these three sides give
\begin{equation}\label{eq:branch}
 \langle u,v\rangle^P_o=P(o,p)+O(1).
\end{equation}
The branch points for $(u,v)$ and $(v,w)$ lie up to bounded error
on $[o,v]$, and the nearer one in word distance lies, up to bounded
error, on the common initial portions of $[o,u]$ and $[o,w]$.
Since $P$-distance from $o$ is nondecreasing up to $B$ along word
geodesics, \eqref{eq:branch} implies the Gromov product inequality
for $P$. In particular its boundary is canonically $\bd$.

For continuity, fix an integer $m>0$. The word ball of radius $m$ is
finite. Hence for all sufficiently large $n$, $|P_n(1,g)-P(1,g)|\le1$
on this ball. By left invariance the same estimate holds on all pairs
of word distance at most $m$. Subdivide any word geodesic
into blocks as above, now of size $m$. The triangle inequality in one
metric and \eqref{eq:BBT} in the other give
\[
 |P_n(u,v)-P(u,v)|\le (B+1)\big(1+d(u,v)/m\big).
\]
Use the uniform lower bound and choose $m$ sufficiently large to get
\eqref{eq:continuity}. Comparing the Poincar\'e series now gives
$\Ent(P_n)\to\Ent(P)$.
\end{proof}

\subsection{Composition of commensurations}
For a fixed isomorphism $\phi:H\to H'$ take any $\phi$-equivariant
map $\Phi:G\to G$, defined on one vertex in each $H$-orbit and then
extended. Use $H$ in \eqref{eq:transfer} to define $\Phi^\sharp$.

\begin{lemma}\label{lem:transfer}
For $P\in\K$,
\[
 \Ent\big((P+\Phi^\sharp P)/2\big)\ge \min_{Q\in\K}\Ent(Q).
\]
\end{lemma}
\begin{proof}
We first work modulo bounded additive differences, which may depend
on the maps. The average $F^\sharp d$ is unchanged by restricting the
equivariance subgroup to a finite index subgroup. Two maps equivariant
for the same isomorphism on a common finite index subgroup are a bounded
distance apart, by checking finitely many orbit representatives.
Thus every average from any representative of any commensuration
agrees up to a bounded difference with a chosen $\rho_F$.

Suppose $F$ is equivariant for $\psi:K\to J$. Let
\[
 N=\phi^{-1}(\core_G(K)),\qquad
 \core_G(K)=\bigcap_{g\in G}g^{-1}Kg .
\]
For a representative $s$ of $Ks\in K\backslash G$, put
$\Phi_s(x)=F(s\Phi(x))$. Since $s\phi(N)s^{-1}\le K$, the map $\Phi_s$ is
equivariant for the isomorphism
\[
 N\longrightarrow\psi(s\phi(N)s^{-1}),\qquad
 l\longmapsto\psi(s\phi(l)s^{-1}).
\]
Computing the outer average over $N\backslash G$ and interchanging
the two finite sums, we obtain
\[
 \Phi^\sharp F^\sharp d=\frac1{[G:K]}\sum_{Ks\in K\backslash G} \Phi_s^\sharp d .
\]
Let $F_s$ be the chosen representative of this last isomorphism.
On a common finite index subgroup both maps have the same equivariance.
Thus $C_s=\sup_x d(\Phi_s(x),F_s(x))<\infty$ and the triangle inequality
gives $|\Phi_s^\sharp d-F_s^\sharp d|\le 2C_s$.

It follows that if $P$ belongs to $\mathcal M$, $\Phi^\sharp P$ is at
bounded distance from a member of $\mathcal M$. Indeed, $\iota$ and
$\Phi^\sharp\iota$ take values in $[0,1]$, and $\Phi^\sharp$ is
linear. Choose $P'\in\mathcal M$ with $|\Phi^\sharp P-P'|$ bounded.
By convexity $(P+P')/2\in\mathcal M$, and this metric has the same
entropy as $(P+\Phi^\sharp P)/2$. This proves the assertion on
$\mathcal M$. For general $P$ approximate
by $P_n$ in $\mathcal M$. The comparison \eqref{eq:continuity}
passes unchanged through $\Phi^\sharp$ and then through $(I+\Phi^\sharp)/2$.
The entropies converge. This last argument does not require a uniform
bound on the additive differences used for compositions.
\end{proof}

\subsection{The equality case}
We use the following consequence of Cantrell--Tanaka
\cite[Theorem~3.10]{CT} (numbering of the arXiv version). On a
non-elementary hyperbolic group, let $P,Q$ be left invariant hyperbolic
metrics quasi-isometric to a word metric. If both have entropy $h>0$, then
\begin{equation}\label{eq:strict}
 \Ent((P+Q)/2)\le h,\quad
 \text{with equality only if }\sup_{u,v}|P(u,v)-Q(u,v)|<\infty .
\end{equation}
Indeed the critical point of the two-variable Poincar\'e series in the
diagonal direction is on the chord between $(h,0)$ and $(0,h)$ in
the equality case. This follows also by comparing small changes in
either exponent, since the metrics are comparable up to a linear
factor and an additive constant. Convexity forces the whole chord to lie
on the Manhattan curve. The cited theorem gives rough similarity, and
if $|P-\lambda Q|$ is bounded, then
$\Ent(P)=\Ent(Q)/\lambda$. Since the two growth rates are equal and
positive, $\lambda=1$.

In particular, the metric minimizing entropy in $\K$ is unique up to
bounded additive error. Indeed, the midpoint of two minimizers belongs
to $\K$, so equality holds in \eqref{eq:strict}. We shall apply the same
observation to the individual terms in an averaged pullback.

\begin{proposition}\label{prop:ell}
There is a single $d_*\in\K$ for which $\ell_{d_*}(\phi(g))=\ell_{d_*}(g)$
for every isomorphism $\phi:H\to H'$ between finite index subgroups
and every $g\in H$.
\end{proposition}
\begin{proof}
Minimize entropy on $\K$ using \cref{lem:compact}, and call the minimizing
metric $d_*$ and its entropy $h$. We have $h\ge\Ent(d)/L>0$.
Fix $\phi,\Phi$ as above, put $N=\core_G(H)$ and choose representatives
$t$ of $H\backslash G$ including $1$. On $N$ the restriction of
$\Phi^\sharp d_*$ is the average of the metrics
\[
 Q_t(k,l)=d_*\big(\phi(tkt^{-1})\Phi(t),\,\phi(tlt^{-1})\Phi(t)\big).
\]
Each is left invariant on $N$, hyperbolic, and quasi-isometric to a word
metric of $N$. Indeed it is the pullback of $d_*$ by an isomorphism
onto a conjugate of $\phi(N)$, namely
$k\mapsto\Phi(t)^{-1}\phi(tkt^{-1})\Phi(t)$. Each has
entropy $h$, since the image has finite index in $G$. The restriction
$P=d_*|_{N\times N}$ also has entropy $h$.

The left invariant metric $(d_*+\Phi^\sharp d_*)/2$ has the same entropy on $N$
as on $G$. By \cref{lem:transfer} that entropy is at least $h$.
On $N$ it is the average of $(P+Q_t)/2$. The entropy of a finite
convex combination is at most the maximum of the entropies, by
H\"older's inequality. More precisely, if the individual entropies
are $h_i>0$ and the weights are $a_i$, the upper bound is
$(\sum_i a_i/h_i)^{-1}$. Indeed, at $s>(\sum_i a_i/h_i)^{-1}$
take reciprocal H\"older exponents
$b_i=(a_i/h_i)/\sum_j(a_j/h_j)$ for the positive weights. The
individual series converge since $s a_i/b_i>h_i$.
Thus if even one summand has entropy
strictly less than $h$ and all are at most $h$, their average has
entropy strictly less than $h$. By \eqref{eq:strict} equality must
hold for each pair $(P,Q_t)$. In particular $P$ and $Q_1$ differ by
a bounded amount. Evaluating on $(1,k^n)$ for $k\in N$, dividing by
$n$ and passing to the limit, we get
\[
 \ell_{d_*}(k)=\ell_{d_*}(\Phi(1)^{-1}\phi(k)\Phi(1))
              =\ell_{d_*}(\phi(k)).
\]
Here the last equality follows from conjugacy invariance. Every element
of $H$ has a positive power in $N$, so the assertion follows by
homogeneity of stable length.
\end{proof}

\section{From stable lengths to a uniform quasi-isometry}\label{sec:rough}

The bound on $|P-Q_1|$ in the proof of \cref{prop:ell} may depend on
$\phi$. This dependence disappeared when we passed to stable lengths.
We now explain how to recover distances with a uniform additive error.
The stable length of a single element gives no information on the
distance of its axis from $1$, since it is invariant under conjugation.
Instead we compare the stable lengths of $a^nb^n$ and $a^nb^{-n}$.
The contributions of the two long pieces cancel on subtracting, leaving
the four Gromov products which occur in a cross-ratio.
The argument uses the connection between marked lengths and rough
cross ratios, as in~\cite{Hao}. All errors in this section depend only
on the single metric $d_*$ and the fixed Cayley graph.

For four distinct points of $\bd$ put
\begin{equation}\label{eq:cr}
 \crat(u,v,w,z)=\Dgp uv1+\Dgp wz1-\Dgp uw1-\Dgp vz1 .
\end{equation}
Changing the basepoint changes this by a bounded amount. Indeed it
does not change the finite-point expression, and approximating distinct
boundary points by vertices costs a uniform additive error. We use the
same observation when approximating distinct boundary quadruples by
other boundary quadruples.

\begin{lemma}\label{lem:cr}
If $f$ is induced by $\phi:H\to H'$, then
\[
 \crat(fu,fv,fw,fz)=\crat(u,v,w,z)+O(1)
\]
uniformly over all such isomorphisms and all distinct quadruples.
\end{lemma}
\begin{proof}
Use $|g|_{d_*}=d_*(1,g)$. In a $\Delta$-hyperbolic metric, if
$s=\Dgp g{g^{-1}}1$ and $|g|_{d_*}>2s+4\Delta$, then
\begin{equation}\label{eq:big}
 \ell_{d_*}(g)=|g|_{d_*}-2s+O(\Delta).
\end{equation}
Indeed, we claim that $|\Dgp{1}{g^{i+1}}{g^i}-s|\le\Delta$ for
all $i\ge1$. For $i=1$ this follows by left invariance. Inductively,
\[
 \Dgp{1}{g^{i-1}}{g^i}=|g|_{d_*}-\Dgp{1}{g^i}{g^{i-1}}
 \ge |g|_{d_*}-s-\Delta>s+\Delta,\qquad
 \Dgp{g^{i-1}}{g^{i+1}}{g^i}=s .
\]
The claim follows from Gromov's four-point inequality. Summing
\[
 |g^{i+1}|_{d_*}-|g^i|_{d_*}=|g|_{d_*}-2\Dgp{1}{g^{i+1}}{g^i}
                    =|g|_{d_*}-2s+O(\Delta)
\]
and dividing by the number of steps gives \eqref{eq:big}.

Take loxodromics $a,b\in H$ with disjoint fixed point pairs and
write $a^\pm,b^\pm$ for their endpoints. As $n\to\infty$,
$a^nb^n\to a^+$ and $(a^nb^n)^{-1}\to b^-$. This follows, for
example, because $\Dgp{a^{-n}}{b^n}1$ stays bounded while both
displacements tend to infinity. Thus for all sufficiently large $n$,
\[
 \ell_{d_*}(a^nb^n)=|a^n|_{d_*}+|b^n|_{d_*}
   -2\Dgp{a^-}{b^+}1-2\Dgp{a^+}{b^-}1+O(1).
\]
Subtract the formula for $b^{-1}$ to obtain
\[
 \tfrac12\big(\ell_{d_*}(a^nb^n)-\ell_{d_*}(a^nb^{-n})\big)
    =\crat(a^-,b^-,b^+,a^+)+O(1).
\]
The error is uniform, although the threshold for $n$ may depend on
the elements. Apply the same formula to $\phi(a),\phi(b)$, taking $n$ large
for both formulas. The left sides agree by \cref{prop:ell}.
The endpoint pairs of loxodromics are dense in $(\bd)^{(2)}$ and
passing to powers places them in $H$ without changing their endpoints.
Continuity of $f$ and the bounded boundary approximation error give the
claim.
\end{proof}

\subsection{Centers of triples}
The cross-ratio is independent of the basepoint up to bounded error.
To recover the Gromov product we specify the basepoint by means of a
triple of boundary points.

A \emph{center} of an ordered triple $T$ of distinct boundary points
is a vertex within a fixed sufficiently large word distance of all
three sides of an ideal triangle with vertices $T$. The set of centers
is equivariant. At any such center all pairwise $d_*$-products of the
triple are uniformly bounded, by \eqref{eq:branch} and passage to
boundary limits. We allow a fixed increase in the centering constant.
Fix one triple $T_0$ with $1$ an allowed center. Thus $x$ is an
allowed center of $xT_0$.

\begin{lemma}\label{lem:centres}
If $x$ is a center of $T$ and $x'$ a center of $fT$, then for all
$\xi\ne\eta$,
\begin{equation}\label{eq:normal}
 \Dgp{f\xi}{f\eta}{x'}=\Dgp{\xi}{\eta}x+O(1).
\end{equation}
For all vertices $x,y$,
\begin{equation}\label{eq:recover}
 d_*(x,y)=\sup_{\xi\ne\eta}
   \abs{\Dgp{\xi}{\eta}x-\Dgp{\xi}{\eta}y}+O(1).
\end{equation}
\end{lemma}
\begin{proof}
Write $T=(t_1,t_2,t_3)$. Off the triple, one has
\[
 \Dgp{\xi}{\eta}x=
    \max_{i\ne j}\crat(\xi,\eta,t_i,t_j)+O(1).
\]
Indeed, evaluate the cross ratios at $x$. The triple products are
bounded, and at most one $t_i$ can have large product with $\xi$,
and at most one with $\eta$. We can therefore choose distinct $i,j$
making both subtracted terms bounded. The same formula at $x'$ and
\cref{lem:cr} give \eqref{eq:normal}. Approximate pairs meeting $T$
by pairs off $T$, using perfectness of $\bd$.

The upper bound on the supremum in \eqref{eq:recover} is the
basepoint inequality for Gromov products. For the reverse, choose
two points $\xi,\eta$ of $xT_0$ such that both have bounded
$d_*$-product with $y$ at $x$. Their mutual product at $x$ is bounded.
The basepoint change formula gives
\[
 \Dgp{\xi}{\eta}y-\Dgp{\xi}{\eta}x
 =d_*(x,y)-\Dgp{\xi}y x-\Dgp{\eta}y x+O(1).\qedhere
\]
\end{proof}

\begin{proof}[Quasi-isometry part of \cref{thm:upgrade}]
Although the average estimate was used on $K$, the map $f=\partial\phi$
is equivariant for all of $H$. Indeed a $\phi$-equivariant map on $G$
is at bounded distance from the map chosen on $K$, as one sees by
comparing their values on representatives of $K\backslash G$.
Choose a center $\Phi_0(x)$ of $f(xT_0)$ for one $x$ in each
$H$-orbit, and put $\Phi_0(hx)=\phi(h)\Phi_0(x)$. These choices are
well-defined because $H$ acts freely on vertices. They remain centers
by equivariance of $f$. Equations \eqref{eq:normal} and
\eqref{eq:recover} give \eqref{eq:rough} for $\Phi_0$,
since $f$ is bijective on boundary pairs.
To see coarse surjectivity, fix $z\in G$ and choose a center $x$ of
$f^{-1}(zT_0)$. The triples $xT_0$ and $f^{-1}(zT_0)$ need not agree.
However, both have center $x$. Applying \eqref{eq:normal} to each gives
\[
 \Dgp{f\xi}{f\eta}{z}=\Dgp{\xi}{\eta}{x}+O(1)
                       =\Dgp{f\xi}{f\eta}{\Phi_0(x)}+O(1).
\]
Equation \eqref{eq:recover} gives $d_*(z,\Phi_0(x))=O(1)$, proving
uniform coarse surjectivity. This suffices for Conjecture~1.1
of~\cite{LKM}, by \cref{lem:compact} and \eqref{eq:L}.
\end{proof}

\subsection{Choosing a bijection}\label{sec:match}

We have to replace $\Phi_0$ by a bijection at uniformly bounded
distance from it. In addition, the replacement has to be equivariant.
For this reason we will match $H$-orbits with $H'$-orbits.

Let $\Gamma$ be the group of boundary homeomorphisms induced by
commensurations. It is a group because one can restrict the domains
to compose, and restrictions have the same boundary map. It contains
the image of the left action $\pi:G\to\operatorname{Homeo}(\bd)$,
by taking inner automorphisms. Let $\mathcal L$ be its closure for the topology
of uniform convergence of maps and inverses.

\begin{lemma}\label{lem:envelope}
The group $\mathcal L$ is locally compact, $\pi$ has finite kernel, and $\pi(G)$
is discrete and cocompact in $\mathcal L$.
\end{lemma}
\begin{proof}
The centers of all triples in a compact subset of the space of distinct
triples form a bounded set. Indeed, if $x$ is a center of a triple,
two entries have bounded product with $1$ at $x$. Their product at
$1$ is at least $|x|-O(1)$ by basepoint change, whereas all pair
products at $1$ are uniformly bounded on the compact subset.
Applying this to $\pi(g)T_0$ shows that only finitely many $g$ can
have this triple in a fixed compact set of distinct triples.
In particular $\pi$ has finite kernel and $\pi(G)$ is closed and discrete.

Consider the elements $u\in\Gamma$ for which $1$ is an allowed center
of $uT_0$. By \eqref{eq:normal} their boundary products at $1$ change
by a uniformly bounded amount. Hence they and their inverses are
equicontinuous, since the $d_*$-products define the boundary topology.
By Arzel\`a--Ascoli their closure $K$ is compact in the homeomorphism
group. Every $u\in\Gamma$ can be left translated by $\pi(G)$ into
this set by bringing a center to $1$. Thus $\mathcal L=\pi(G)K$, since the
product of a closed set and a compact set is closed in a topological
group. Finally a neighbourhood of the identity in $\mathcal L$ with $uT_0$
in a fixed compact neighbourhood of $T_0$ meets only finitely many
$\pi(g)K$. To see this, if $u=\pi(g)k$, the triples $kT_0$ range over
a compact set and their centers are bounded. Translating these centers
by $g$ gives bounded centers of $uT_0$, so $|g|$ is bounded.
This proves local compactness.
\end{proof}

\begin{proof}[Bijection part of \cref{thm:upgrade}]
Let $\mu$ be a left Haar measure on $\mathcal L$. We compare the two coverings
of $\mathcal L$ by the translates $\pi(y)K$ and $f\pi(x)K$, for $x,y\in G$.
If the translates formed partitions and $\pi$ were faithful, we could
use the measures of the intersections, divided by $\mu(K)$, as the
entries of a doubly stochastic matrix. To take care of overlaps put
\[
 \vartheta(u)=\frac{\one_K(u)}
 {\#\{\gamma\in\pi(G):\gamma u\in K\}}.
\]
The denominator is finite and positive and is constant on each
$\pi(G)$-orbit. Hence $\sum_{\gamma\in\pi(G)}\vartheta(\gamma u)=1$.
Since countably many translates of $K$ cover $\mathcal L$, we have
$0<\int_{\mathcal L}\vartheta\,d\mu<\infty$. Put
\[
 W(x,y)=
 \frac{\int_{\mathcal L}\vartheta(\pi(x)^{-1}f^{-1}u)
                    \vartheta(\pi(y)^{-1}u)\,d\mu(u)}
      {|\ker\pi|\int_{\mathcal L}\vartheta\,d\mu}.
\]
Summing either factor in the numerator over the corresponding vertex
gives $|\ker\pi|$. Thus left invariance of $\mu$ gives row and column
sums one. Further, $f\pi(h)=\pi(\phi(h))f$ implies
$W(hx,\phi(h)y)=W(x,y)$.
If $W(x,y)>0$, the corresponding translates intersect, whence
$\pi(y)^{-1}f\pi(x)\in KK^{-1}$. It follows that $y^{-1}\Phi_0(x)$ is
a center of a triple in the compact family $KK^{-1}T_0$. In particular,
$d(y,\Phi_0(x))$ is uniformly bounded.

On $H\backslash G$ and $H'\backslash G$ use the finite matrix
\[
 \overline W(Hx,H'y)=\sum_{h\in H} W(x,\phi(h)y).
\]
This is well-defined and has row sums one. Its column sums are
also one, by rewriting the summands as $W(h^{-1}x,y)$. In particular
the two indices agree. For any set of rows, their total mass equals
their cardinality and is supported on at least that many columns.
Hall's theorem gives a perfect matching through positive entries.
For each matched pair choose representatives $x,y$ with $W(x,y)>0$
and set $\Phi(hx)=\phi(h)y$. This is an equivariant bijection at
uniformly bounded distance from $\Phi_0$. Thus \eqref{eq:rough} holds
after enlarging $C$, and the same estimate holds for the inverse.
The comparison of $d_*$ with $d$ now gives the bi-Lipschitz bounds,
since nonzero word distances are at least one.
\end{proof}

\begin{remark}
The sum of the entries of $\overline W$ equals both $[G:H]$ and
$[G:H']$. Thus the proof also gives finite index rigidity in the
present setting, independently of \cite{Laz}, where the result is
proved for all non-elementary hyperbolic groups. Only the upper bound
on average distortion was used in the proof of \cref{thm:upgrade}.
\end{remark}

\subsection{An application to negatively curved manifolds}
\begin{corollary}\label{cor:manifold}
Let $M$ be a closed Riemannian manifold of strictly negative sectional
curvature and dimension at least three. Every homotopy equivalence between
connected finite covers of $M$ is homotopic to a smooth map $u$ with
\[
 \sup_{x\in M_1,\ \|v\|=1}\|D_xu(v)\|\le C(M).
\]
A homotopy inverse can independently be chosen with the same bound.
\end{corollary}
\begin{proof}
The universal cover $W$ is a Hadamard manifold, and its visual boundary
is a sphere of dimension at least two. Thus $G=\pi_1 M$ is geometrically
rigid. Fix $p\in W$ and a smooth partition of unity $(\theta_g)_{g\in G}$
formed by translates of a compactly supported bump about $p$ divided by
their positive sum. It has bounded multiplicity and uniformly bounded
first derivatives. If $\phi$ is induced by the homotopy equivalence, use
\cref{thm:main} and set $y_g=\Phi(g)p$. At any $x$, the points $y_g$
for the active indices have uniformly bounded diameter $B$. Indeed the
corresponding $gp$ lie a bounded distance apart, the orbit map is a
quasi-isometry, and $\Phi$ has the uniform upper bound.

Let $\widetilde u(x)$ be the unique minimum in $y$ of
$\frac12\sum_g\theta_g(x)d_W(y,y_g)^2$. The Hessian in $y$ is bounded
below by the identity by nonpositive curvature. This also follows
from the second variation along the geodesic on $[0,1]$ from $y_g$
to $y$, since its index form for an endpoint variation $v$ is at
least $\int_0^1\|\nabla_t J\|^2\,dt\ge\|v\|^2$ for the variational
field $J$ vanishing at $0$. The minimum lies in the closed $B$-ball
about each active $y_g$ by convex projection. Differentiating the
zero-gradient equation gives smoothness and
$\|D_x\widetilde u\|\le B\sum_g\|d\theta_g(x)\|$, uniformly bounded.
The construction is $\phi$-equivariant. Geodesic interpolation with
the original lift descends to the required homotopy. Apply the same
construction to the inverse homotopy class.
\end{proof}
This proves the pointwise upper estimate in the manifold setting.
A positive pointwise lower bound on $\|D_xu(v)\|$ for the same map
would require a further argument.

\subsection{Two remarks on the hypotheses}
We record first that an arbitrary map satisfying the average bound
need not satisfy the conclusion of \cref{thm:upgrade}. If $H$ has index $n>1$, choose
$|a|=n$ and use $F(h)=ha$ for $h\in H$, with $F(x)=x$ off $H$.
This represents the identity on $H$ and has $\mathcal A_H(F)\le3|S|$,
since for each generator at most two cosets have an endpoint in $H$.
Yet $d(F1,Fs)\ge n-1$ for $s\in S\setminus H$. Thus for groups with
unbounded finite indices one cannot control an arbitrary witness
of the average estimate.

For the weaker definition of rigidity using only $|\Out(G)|<\infty$, a
hyperbolic triangle group gives an exception. It has a finite-index
closed orientable surface subgroup. Powers of a nonseparating Dehn
twist on that subgroup send a transverse homology class to classes
of linearly growing norm. This forces unbounded stable word lengths
on a fixed element, by the Lipschitz bound for abelianization in
the surface word metric and the finite-index comparison of word
metrics. It contradicts \eqref{eq:pointwise}.

\section{A local coboundary inequality}\label{sec:colour}

We turn to the proof of \cref{thm:average}. We recall the difficulty
that arises on dropping residual finiteness. A cochain obtained by
pulling back a target edge may take the value one on most edges
incident to a vertex. Changing its value by a coboundary at that
vertex shortens its support. For an equivariant map a change has to
be made on a whole orbit, and the stars of vertices of the orbit may
overlap. We will keep track of the vertices where this shortening
would be possible and estimate their contribution separately.

In \cref{sec:colour,sec:average} assume $G$ is geometrically rigid.
Choose a sufficiently
large integer $r$. Write $\E_r$ for the ordered pairs of vertices at
word distance in $[1,r]$, and $\T_r$ for the ordered triples of distinct
vertices of diameter at most $r$. The common degree is
$m=|B_d(1,r)|-1$. A binary cochain $\lambda$ is a symmetric function
$\E_r\to\F_2$. Write $|\lambda|$ for the size of its support, counting
both orientations. Let $\delta\lambda$ be its sum on each triangle
over $\F_2$, and put
\[
 Z(\lambda)=\left\{u:\ \#\{v:\lambda(u,v)=1\}>2m/3\right\}.
\]

\begin{proposition}\label{prop:binary}
For sufficiently large fixed $r$, every finitely supported binary
cochain satisfies
\begin{equation}\label{eq:binary}
 |\lambda|\le C_r\big(|\delta\lambda|+|Z(\lambda)|\big).
\end{equation}
\end{proposition}

We say that an edge is \emph{marked} if $\lambda$ takes the value
one on it. A vertex outside $Z(\lambda)$ has at least $m/3$ neighbours on
unmarked edges. Where $\lambda$ is a coboundary, these neighbours
have the same colour as the vertex. We prove that near an edge joining
different colours, many such edges must occur farther out, with
uniformly bounded multiplicity when counted from a fixed origin.

\subsection{Many directions of each colour}
Choose $\delta\ge 1$ large enough for thin triangles and the
four-point Gromov product inequality in $X$. We will take $r$ large
in terms of $X$. For $v,w\in G$, the proportion of $u\in B_d(v,r)$
with $\gp uwv>r/10$ tends uniformly to zero as $r\to\infty$.
Indeed, if the set is nonempty, such $u$ lie in a ball of radius
$9r/10+O(\delta)$ about a point of $[v,w]$ at distance $r/10$
from $v$. The ratio of the two ball sizes tends to zero by
nonamenability. Indeed the edge isoperimetric inequality and bounded
degree give $|B_d(1,t+1)|\ge (1+c)|B_d(1,t)|$ for a fixed $c>0$.
The proportion with $d(v,u)<9r/10$ likewise tends to zero.
Choose $r$ so large that these exclusions for any three prescribed
$w$, together with the short steps, remove fewer than $m/4$
neighbours, and take $r>1000\delta$.

\begin{lemma}\label{lem:directions}
Fix $p$, a vertex $v$ at distance at most $r$ from $p$, and a vertex
$o$. Suppose a binary colouring of $B_d(p,n+2r)$ has at least
$m/3$ same-colour neighbours in $\E_r$ at each vertex in
$B_d(p,n+r)$. For every fixed $k$ and all sufficiently large $n$,
the shell $n\le d(p,u)\le n+r$ contains $k$ vertices of the colour of
$v$ with
\[
   \gp oup\le 3r,\qquad \gp u{u'}p\le C(k,r)
       \quad\text{for distinct chosen vertices}.
\]
\end{lemma}
\begin{proof}
Build a binary tree of same-colour steps from $v$, stopping each branch
when it first reaches distance $n$ from $p$. Choose steps of length in
$[9r/10,r]$ whose product at the current vertex with the preceding
vertex is at most $r/10$. For the first step impose this condition
with $o$ instead. Choose two successors with mutual product at most
$r/10$ there. The exclusions above allow these choices.

For clarity, on any chain $v_0,\ldots,v_j$ with these length and turn
bounds we have
\[
 \gp{v_0}{v_{i+1}}{v_i}\le r/10+\delta\quad(1\le i<j).
\]
Indeed $\gp{v_0}{v_{i-1}}{v_i}\ge 9r/10-r/10-\delta$ by induction,
and the four-point inequality gives the assertion from the turn at
$v_i$. Thus distance from the start increases by at least $r/2$
per step. Applying the same estimate in reverse shows that the
product of the two ends of the chain at any interior vertex is at
most $r/10+2\delta$. For this last assertion compare the far end
to $v_{i+1}$ at $v_i$, where their product is at least
$9r/10-r/10-\delta$.

In particular all branches reach the shell, and their endpoints have
product at $v$ with $o$ at most $r/10+2\delta$, by comparison with
the first step. The path joining two branches through their first
divergence satisfies the same turn bounds. Their endpoint product
at the divergence vertex is bounded accordingly. Choose distinct
prefixes of a fixed length $j$ with $2^j\ge k$ and extend each to
the shell. For $n>(j+2)r$ all those prefixes occur. Changing the
basepoint to $p$ costs at most $(j+1)r$ in the product estimate.
\end{proof}

\subsection{Crossings on a remote sphere}

\begin{lemma}\label{lem:shell}
There is $M$ depending on $G,S,r$ such that for every integer $k$ and
all sufficiently large $n$ the following holds. Suppose $p,q$ are
neighbours in $\E_r$ of different colours for a colouring as in
\cref{lem:directions}. Given any vertex $o$, there are at least $k$
distinct ordered edges $(u,v)\in\E_r$ between different colours satisfying
\begin{equation}\label{eq:shell}
 n\le d(p,u),\,d(p,v)\le n+r,\qquad \gp oup\le M .
\end{equation}
In particular $M$ is chosen before $k$.
\end{lemma}

\begin{proof}
Translate $p$ to $1$. We detail the uniformity in the statement.
By \eqref{eq:visual} the vertices given by \cref{lem:directions}
are at $\sigma_1$-distance at least $\epsilon=c^{-1}e^{-3ar}$
from $o$ when $n>3r$. Let $\epsilon'>0$ be the clearance from
\cref{lem:avoid} for $\epsilon$. Fix $M$ so large that
$c e^{-aM}<\epsilon'/3$.

If the assertion fails for some $k$, take $n_i\to\infty$, such
colourings, and $o_i\to w$ in the compactification. For each colour
take $k+1$ vertices as in \cref{lem:directions}, starting at $p$ and
at $q$ respectively. After subsequence extraction they limit to $k+1$
distinct boundary points within each colour by the product bound.
Each limit has clearance at least $\epsilon$ from $w$. There are
fewer than $k$ ordered edges satisfying \eqref{eq:shell} between
different colours. After another subsequence their initial vertices
have a set $P$ of limits with $|P|<k$, and their terminal vertices
have the same limits since the edges have bounded length.
Choose a limit point of each colour outside $P$, denoted by $\alpha,\beta$.

By \cref{lem:avoid}, $\alpha,\beta$ lie in an open connected set $U$
with closure at distance at least $\epsilon'$ from $w$. The set
$U\setminus P$ is path connected. Indeed in a locally path connected
continuum without local cut points, deleting one point from a
connected open set leaves it connected, and one can repeat this
finitely many times. In terms of ends, if a punctured connected open
set disconnected, two of its components would accumulate at the
puncture and give distinct ends of the punctured boundary. To see
this, join a point of each component to the puncture by a path in
the open set, stopping at its first hit. The paths approach that
point in different components outside the compact complement of
the open set. Choose a compact path in $U\setminus P$ from $\alpha$ to $\beta$.

We explain the passage from this path to the finite shell. Every
vertex $z$ lies within a uniform constant $C_X$ of a ray from $1$.
For example, translate a fixed bi-infinite geodesic to pass through
$z$ and use a thin ideal triangle. It follows that for a vertex $z$
of the shell, a point at time $n_i$ on such a ray can be reached from
$z$ in the shell by first going back to radius $n_i$ along $[1,z]$,
then taking one step of length $O(C_X+\delta+1)$ by thin triangles.
We chose $r$ also larger than this bound. The endpoints of the rays
for our two selected shell vertices converge to $\alpha,\beta$.
Join them to $\alpha,\beta$ by paths of diameter tending to zero
using local path connectivity. The enlarged paths stay a positive
distance from $P$ and at distance at least $\epsilon'/2$ from $o_i$
for large $i$.

Project the enlarged paths to radius $n_i$ using geodesic rays.
Concretely, subdivide the parameter interval finely enough that
successive directions have product at $1$ at least $n_i+10\delta$.
At radius $n_i$ the corresponding vertices are within $O(\delta)$
of each other, hence joined in $\E_r$ if distinct. Projection changes
the direction in the compactification metric by $O(e^{-a n_i})$.
The short initial and terminal connections also stay within $o(1)$
in that metric of their limiting directions. Thus the resulting
shell path avoids a fixed neighbourhood of $P$ and has distance
at least $\epsilon'/3$ from $o_i$ for large $i$. Every vertex $u$ on it
satisfies $\gp{o_i}u1\le M$. Its endpoints have different colours.
A change of colour produces an edge counted in \eqref{eq:shell}
away from $P$, contrary to the choice of $P$.
\end{proof}

\begin{proof}[Proof of \cref{prop:binary}]
Fix $o\in G$ and $M$ as in \cref{lem:shell}. If $u$ is fixed, then
the number of ordered pairs $(p,q)\in\E_r$ with
\[
 n\le d(p,u)\le n+r,\qquad \gp oup\le M
\]
is bounded by some $J$ independent of $n,o,u$. Indeed $p$ is within
$M+O(\delta)$ of $[o,u]$ and the shell condition restricts the nearest
point to a segment of bounded length. There are at most $m$ choices
of $q$ per $p$.

Take $k>2J$ and then fix $n$ according to \cref{lem:shell}.
The Rips complex at parameter $r$ is simply connected. Indeed take
$r$ at the outset larger than the relator lengths of a finite
presentation on $S$. Replace each Rips edge by a geodesic using a
fan of triangles, and fill the relator loops by fans as well.
There exists $R_0=R_0(n,r)$ such that
if $\delta\lambda$ vanishes on the triangles in $B_d(p,R_0)$, then
$\lambda$ on $B_d(p,n+2r)$ is the edge difference of a binary colouring.
Indeed, take finitely many cycles generating the cycle space of this
smaller finite graph, fill them in the Rips complex, and use translation
to make a common bound on the radii of the fillings.

Discard the marked ordered edges $(p,q)$ having, within that enlarged
ball about $p$, a defect triangle or a vertex of $Z(\lambda)$. Bounded
geometry bounds their number by $C_r(|\delta\lambda|+|Z(\lambda)|)$,
since $n,R_0$ are now fixed. At each remaining marked edge the colouring
satisfies the hypotheses of \cref{lem:shell}. Charge that edge to $k$
marked ordered edges as in \eqref{eq:shell}. Each receives at most $J$
charges. Thus at most $J|\lambda|/k<|\lambda|/2$ edges remain when
$\lambda\ne0$. This proves \eqref{eq:binary}.
\end{proof}

\begin{remark}
For a minimum-size primitive we have $Z(\lambda)=\varnothing$ by
flipping one vertex. Thus \eqref{eq:binary} also directly gives the
positive first coboundary Cheeger constant for this Rips complex.
For the application below we need the version allowing exceptional stars.
\end{remark}

\section{Average distortion without residual finiteness}\label{sec:average}

Fix $r,m$ from \cref{prop:binary}. Let $\phi:H\to G$ be injective
with $[G:H]<\infty$. Choose a $\phi$-equivariant vertex map
$F:G\to G$ minimizing the integer
\[
 \operatorname{TotalDist}_r(F)=\sum_{H(u,v)\in H\backslash\E_r} d(Fu,Fv).
\]
The class is nonempty by freeness on vertices. No injectivity
radius of the quotient is assumed.

Here is the reason for introducing midpoints in the next proof.
A change on the orbit of $x$ can move both endpoints of an edge.
Comparing the original map with the midpoint map allows us to estimate
the change in total distortion in terms of distances in which only
one endpoint moves.

\begin{lemma}[Variation of one vertex orbit]\label{lem:star}
For any fixed $b$ there is $T=T(b,X)$, independent of $r$, such that for every vertex
$x$ and every target vertex $z$ with $d(Fx,z)>T$,
\[
 \#\{v:(x,v)\in\E_r,\ d(z,[Fx,Fv])\le b\}\le 2m/3.
\]
\end{lemma}
\begin{proof}
For four vertices $a,a',b_0,b_0'$ and choices of vertex midpoints
on geodesics one has
\begin{equation}\label{eq:mid}
 d(\operatorname{mid}(a,a'),\operatorname{mid}(b_0,b_0'))
 \le \tfrac12\big(d(a,b_0')+d(a',b_0)\big)+C_X .
\end{equation}
Indeed approximate the six points by a metric tree up to a bounded
additive error. Images of the chosen midpoints lie uniformly near
the tree midpoints, where the inequality follows from convexity
with the second interval reversed.

Choose a positive integer $T$ large compared with $b+C_X+1$.
Let $F'(x)$ be the vertex $T$ steps from $Fx$ on $[Fx,z]$ and
extend this change equivariantly on $Hx$, leaving the other orbits
fixed. Define $M$ by choosing midpoints of $F,F'$ equivariantly on
each vertex orbit, with unchanged vertices fixed. Apply \eqref{eq:mid}
on edges incident to $Hx$. The number of affected ordered edge
orbits is at most $2m$. Reversing ordered pairs permutes their
orbits, so the two sums of mixed distances in \eqref{eq:mid} agree.
Subtracting the old sum therefore gives
\begin{equation}\label{eq:variation}
 0\le \operatorname{TotalDist}_r(M)-\operatorname{TotalDist}_r(F)
 \le \sum_{v:(x,v)\in\E_r}
     \big(d(F'(x),Fv)-d(Fx,Fv)\big)+2m C_X .
\end{equation}
The mixed sum changes only when the first vertex is in $Hx$,
where it has a unique representative starting at $x$. This includes
edges whose two ends are in $Hx$, even if an element reverses the
edge. On the indicated $k$ edges through the $b$-ball about $z$ the
difference is at most $-T+2b$ by the triangle inequality through
$z$. On the remaining edges it is at most $T$. If $k>2m/3$, the
upper bound is at most $-mT/3+2mb+2mC_X$, a contradiction.
\end{proof}

\subsection{Thresholds of a rational bicombing}
Use Mineyev's antisymmetric equivariant homological bicombing $q$
on $X$, in the form of Mineyev--Monod--Shalom
\cite[Propositions~10 and 11 and equation~(2)]{MMS}, following~\cite{Min}.
It has $\partial q[a,b]=b-a$. For fixed constants $b_*,U,V$ it satisfies
\begin{align*}
 \supp q[a,b]&\subset N_{b_*}([a,b]),\qquad
          |q[a,b](f)|\le U,\\
 \|q[a,b]+q[b,c]+q[c,a]\|_1&\le V.
\end{align*}
We evaluate a chain on an oriented edge $f$ with opposite signs for
the two orientations. Counting both orientations multiplies norms by
a fixed factor. In particular,
$\sum_{f\in\E_1}|q[a,b](f)|\ge d(a,b)$ by testing against distance
from $a$. We can use the antisymmetric coefficients on geometric
edges even when the chain model starts with independent directed edges,
by passing to the signed difference on each pair.

For $f\in\E_1$ and $0\le t\le U$ define a binary cochain on $\E_r$
by
\begin{equation}\label{eq:threshold}
 \lambda_{f,t}(u,v)=\one_{\{|q[Fu,Fv](f)|>t\}} .
\end{equation}
It is symmetric. It has finite support for fixed $f$, since there
are finitely many source edge orbits, each chain has finite support,
and $\phi$ is injective with free target action on ordered edges.
Equivariance of the bicombing gives
$\lambda_{\phi(h)f,t}(hu,hv)=\lambda_{f,t}(u,v)$.

We will integrate the two terms on the right hand side of
\eqref{eq:binary} separately. The term involving $\delta\lambda$ is
controlled by the bounded area of the bicombing. The exceptional
vertices are controlled by the minimality of $F$.

For any fixed source triangle $\Delta$ we have
\begin{equation}\label{eq:defect}
 \sum_{f\in\E_1}\int_0^U
       \one_{\{\delta\lambda_{f,t}(\Delta)\ne0\}}\,dt\le C .
\end{equation}
To see this, orient its sides cyclically and denote the three
coefficients at $f$ by $a_1,a_2,a_3$. If at most two are nonzero,
say $a_3=0$, then the measure of levels with odd parity is
$\big||a_1|-|a_2|\big|\le |a_1+a_2+a_3|$. Sum using the bounded area
of $q$. The remaining $f$ lie near all three sides of a geodesic
triangle. This intersection has uniformly bounded diameter by thin
triangles, including for degenerate triangles. Bounded valence and the
bound $U$ control their total contribution.

For any fixed source vertex $x$ we likewise have
\begin{equation}\label{eq:stars}
 \sum_{f\in\E_1}\int_0^U
       \one_{\{x\in Z(\lambda_{f,t})\}}\,dt\le C .
\end{equation}
Indeed, if $x\in Z(\lambda_{f,t})$, more than $2m/3$ of the geodesics
to the images of its neighbours pass within $b_*+1$ of the initial
vertex of $f$. By \cref{lem:star} that vertex is within bounded
distance of $Fx$, leaving only boundedly many choices of $f$.

\begin{proof}[First-moment part of \cref{thm:average}]
Write $J=\phi(H)$. Integrate \eqref{eq:binary} for \eqref{eq:threshold}
and sum over the $J$-orbits of ordered target edges. In each sum we
switch from all source cells and one representative per target orbit
to all target edges and one representative per source orbit. Both
count the orbits of pairs under the diagonal $H$-action since the
actions on ordered cells and on ordered target edges are free.
Nonnegativity justifies the switch even when $[G:J]=\infty$. We get
\begin{align*}
 \operatorname{TotalDist}_r(F)
 &\le \sum_{H(u,v)\in H\backslash\E_r}
             \sum_{f\in\E_1}|q[Fu,Fv](f)|\\
 &=\sum_{Jf\in J\backslash\E_1}\int_0^U|\lambda_{f,t}|\,dt\\
 &\le C_r\sum_{Jf\in J\backslash\E_1}\int_0^U
          \big(|\delta\lambda_{f,t}|+|Z(\lambda_{f,t})|\big)\,dt\\
 &\le C'_r\big(|H\backslash\T_r|+[G:H]\big)\le C''_r [G:H].
\end{align*}
The penultimate inequality uses \eqref{eq:defect} and \eqref{eq:stars}.
Since $\E_1\subset\E_r$, this proves the first-moment estimate.
\end{proof}

\subsection{A uniform moment of order greater than one}\label{sec:moment}

For commensurations the preceding proof already suffices. To treat
injections we need a little more than the first moment.
We now retain the information about \emph{which} edges were counted
against one another in the proof of \cref{prop:binary}. The resulting
operator has norm strictly less than one on $\ell^1$ and bounded norm
on $\ell^\infty$. We give the elementary estimate on $\ell^p$ below.

The counting proof gives more than a total sum bound. For an ordered
source edge $e=(u,v)\in\E_r$ define
\[
 W(e)=\sum_{f\in\E_1}|q[Fu,Fv](f)|
      =\sum_{f\in\E_1}\int_0^U \lambda_{f,t}(e)\,dt .
\]
We have $W(e)\ge d(Fu,Fv)$. We retain the assignment of marked edges
to other marked edges from the proof of \cref{prop:binary}. For each
target edge $f$ choose the source origin $o_f$ equivariantly, so
$o_{\phi(h)f}=ho_f$, possible by freeness on ordered edges. When an
edge is not discarded, choose the $k$ recipients from that proof
equivariantly in $(e,f)$ and measurably in $t$. For example, fix an
ordering by relative source coordinates and take the first $k$ available
recipients. Only finitely many tests in a fixed ball are involved.

For a fixed source edge $e$, the measure of all $(f,t)$ for which $e$
is marked and discarded is bounded by a constant $C$. Here the measure
is counting measure in $f$ times Lebesgue measure in $t$. Indeed each
discard requires a defect triangle or an exceptional vertex within a
fixed ball, so this follows from \eqref{eq:defect} and \eqref{eq:stars}.
Let $A(e,e')$ be $1/k$ times the measure for which $e$ is marked,
retained and assigned to $e'$. Thus
\begin{equation}\label{eq:rowcol}
 W(e)\le C+\sum_{e'}A(e,e'),\qquad
 \sum_e A(e,e')\le\theta W(e'),\qquad \theta=J_0/k<1/2 .
\end{equation}
Here $J_0$ denotes the multiplicity bound called $J$ in the proof of
\cref{prop:binary}. The second inequality holds for each $(f,t)$ before
integration since its origin is fixed and every recipient is marked.

Set $P(e,e')=A(e,e')/W(e')$ when the denominator is positive, and
set it to zero otherwise. This nonnegative matrix has column sums at
most $\theta$ and row sums at most a fixed $D_0$, since each row has
bounded support in a ball about $e$ and each entry is at most $\theta$.
It descends to the finite set $H\backslash\E_r$ by summing over all
translates of the second argument. Row sums remain the same, and so do
column sums since $P$ is diagonally invariant and the action on ordered
edges is free. As $W$ is invariant, \eqref{eq:rowcol} becomes
$W\le C\mathbf 1+PW$ on this finite set. For $p>1$, weighted
H\"older in each row and then the column bound give
\[
 \|PW\|_p^p\le D_0^{p-1}\theta\|W\|_p^p .
\]
Choose $p>1$ so close to one that $D_0^{p-1}\theta<1$. Absorbing
this term gives
$\sum_{He} W(e)^p\le C' |H\backslash\E_r|$.
This proves \eqref{eq:moment} and completes the proof of \cref{thm:average}.\hfill$\square$

\subsection{Two further estimates for representatives}

\begin{corollary}[Minimizers on a large source Rips graph]\label{cor:max}
Let $X$ now be any fixed connected graph with a free cocompact
$G$-action, with graph metric $d$. Let $\phi:H\to H'$ be a
commensuration, and let $\Phi$ be the uniform representative on $X$
from \cref{thm:upgrade}. For $r$ sufficiently large let $F$ be
\emph{any} equivariant minimizer of the sum of lengths on the
$r$-Rips edges modulo $H$, still measuring target lengths in $X$.
Then
\[
 \sup_x d(Fx,\Phi x)\le C(X),\qquad
 \max_{d(x,y)=1} d(Fx,Fy)\le C'(X).
\]
In particular, mapping edges to geodesics gives
$\max_e\ell(F(e))\le rC'(X)$ for the minimizers
$Y_r^{(1)}\to X$ of~\cite{LKM}, when $r$ is fixed and sufficiently
large. Use ordered edges if the Rips action has inversions.
\end{corollary}
\begin{proof}
The proof of \cref{lem:star} applies verbatim with $m$ the number of
$r$-neighbours of the chosen $x$, since only the edges incident to
its orbit are used. In the absence of inversions, counting ordered
edges simply doubles the energy.
Let $M$ be the maximum of $d(Fx,\Phi x)$, attained modulo $H$.
Fix a maximizing $x$ and set $p=\Phi x$, $q=Fx$.
For a constant $a_0$ independent of $x,q,r$, more than $2m/3$
neighbours $v$ in $\E_r$ satisfy
\[
   d(x,v)\ge 9r/10,\qquad \gp{q}{\Phi v}p\le a_0.
\]
Indeed write $C_0$ for the bi-Lipschitz constant of $\Phi$ on vertices
and take $w=\Phi^{-1}q$. By stability of quasi-geodesics,
$\gp{q}{\Phi v}p$ is at most $C_0\gp wv x+O(1)$, by comparing the distance from $p$ to
$[q,\Phi v]$ with the image of a nearest point on $[w,v]$.
For any fixed sufficiently large $a_1$, the proportion with
$\gp wv x>a_1$ is uniformly small by the same ball count as in
\cref{lem:directions}, now with cutoff $a_1$ instead of $r/10$.
Here $X$ has positive edge expansion by nonamenability, and a ball
with arbitrary center can be moved by $G$ to have center within a
fixed distance of $x$. Thus the same ball comparison holds uniformly.

For each of these neighbours the maximality of $M$ gives
\[
 \gp{p}{\Phi v}q\ge M-a_0,\qquad
 \gp{Fv}{\Phi v}q\ge d(q,\Phi v)-M
                      \ge d(p,\Phi v)-2a_0 .
\]
Thus $\gp p{Fv}q\ge\min\{M-a_0,9r/(10C_0)-C_0-2a_0\}-\delta$.
Take $b$ a fixed fellow-travelling constant for $X$ and
$T=T(b,X)$ from \cref{lem:star}. If both $r$ and $M$ are sufficiently
large, every one of these geodesics $[q,Fv]$ passes within $b$ of the
vertex at distance $T+1$ from $q$ on $[q,p]$. This contradicts
\cref{lem:star}. The threshold for $M$ is independent of $r$.
\end{proof}

\begin{proposition}[Comparing two representatives]\label{prop:compare}
Let $G$ be a non-elementary hyperbolic group, let $H\le G$ have
finite index and let $\phi:H\to G$ be an injection.
For any two $\phi$-equivariant vertex maps $F_1,F_2:G\to G$,
\[
 \frac1{[G:H]}\sum_{Hx} d(F_1x,F_2x)
 \lesssim 1+\mathcal A_H(F_1)+\mathcal A_H(F_2).
\]
\end{proposition}
\begin{proof}
Return to the original Cayley graph. For a fixed oriented target edge
$f$ put $u_f(x)=q[F_1x,F_2x](f)$. This function has finite support as in
\eqref{eq:threshold}. Nonamenability of the source gives
$\sum_x|u_f(x)|\lesssim\sum_{(x,y)\in\E_1}|u_f(x)-u_f(y)|$
by applying the edge isoperimetric inequality to level sets of $|u_f|$.
Sum over target edge orbits and exchange orbit representatives as
above. On the left we obtain at least $\sum_{Hx}d(F_1x,F_2x)$. On
the right the sum over all $f$ for an edge $(x,y)$ is bounded by
\[
 C\big(1+d(F_1x,F_1y)+d(F_2x,F_2y)\big)
\]
by splitting the quadrilateral into two triangles, using bounded area
and the linear norm bound for $q$ from its support and coefficient
bounds. Sum over source edge orbits and divide by $[G:H]$.
\end{proof}

\section{Commensurable co-Hopficity}\label{sec:injection}

We prove \cref{thm:sn}. We use the moment hypothesis and the comparison
of representatives in \cref{prop:compare}. Neither boundary extension
nor quasiconvexity of the image is assumed.

Fix an injection $\phi:H\hookrightarrow G$, with $H$ of finite index.
Suppose $J=\phi(H)$ has infinite index. We describe the argument.
Start with a random walk of length $N$. Lift it successively through
the injection using finite coset sets. At each level we may insert
one extra group element at a random position. We will arrange that
\begin{enumerate}[label=(\roman*)]
\item the expected word length of the output after $n$ levels is
      $O(N+n)$,
\item at each level the Shannon entropy of the output increases by
      at least $c\log N-O(1)$.
\end{enumerate}
Taking $n=\lfloor\epsilon N\rfloor$ for a fixed small $\epsilon>0$
will contradict exponential word-ball growth. To obtain the second estimate we detect the position at which a
geodesic changes from spending most of its time near $J$ to spending
most of its time away from $J$.
We first show how to recover this position. We shall then have to
verify that the hypotheses of the resulting lemma persist under a
number of successive lifts proportional to $N$.

\subsection{Recovering the position of an insertion}\label{sec:read}

Fix a geodesic from $1$ to each vertex. Work throughout with integer
parameters. Fix a hyperbolicity constant $\delta\ge1$, and a constant
$E$ such that two geodesics from a vertex stay within $E$ synchronously
up to the Gromov product of their endpoints. All distances to subsets
use $d$.

Suppose first that a path in $J$ from $1$ to $U$ stays close to
$[1,U]$. Inserting $b$ at a vertex $p$ leaves the initial part of the
path unchanged and translates the remaining part by $pbp^{-1}$.
We would like to detect $p$ by looking for the place where a geodesic
to the new endpoint leaves a neighborhood of $J$. There are two
difficulties. The path need only come close to most points of $[1,U]$,
and a geodesic can return to a neighborhood of $J$ many times. We
therefore compare proportions of time spent near $J$ on the two sides
of the proposed insertion. The parameter $s$ below measures distance
along the geodesic, whereas $i$ is an index in the given list.

\begin{lemma}[Insertion and recovery]\label{lem:read}
Fix $0<\nu<1$, $K_0\ge1$ and set $\beta=\nu/1000$. Given a radius
$R\ge1$, there exist a finite set $\mathcal B\subset G$, constants
$A_0,C_0'$ and the following rule for every sufficiently large $N$.
Its input is any list
\[
  1=X_0,X_1,\ldots,X_N=U,\qquad X_i\in J.
\]
Choose $s$ uniformly in $I_N=[\nu N/4,\nu N/2]\cap\mathbb Z$ and
$b$ uniformly in $\mathcal B$, independently. The rule either skips
the insertion, giving $Y=U$, or inserts $b$ after an index $i$,
giving
\begin{equation}\label{eq:insert}
      Y=X_i b X_i^{-1}U.
\end{equation}
The following properties hold.
\begin{enumerate}[label=(\alph*)]
\item For any input the probability of a specified pair $(i,b)$
      being used is at most $A_0/(N|\mathcal B|)$.
\item If $\nu N\le |U|\le K_0N$ and at most $\beta N$ vertices of
      $[1,U]$ are farther than $R$ from the list, then the probability
      of insertion is at least $1/2$.
\item Given $Y$ alone, there are at most $C_0'$ possible $U$, over
      all input lists. Over all successful insertions giving $Y$,
      there are also at most $C_0'$ possible values of $s$.
\end{enumerate}
All constants are independent of $N$ and the list.
\end{lemma}

\begin{proof}
We start with an elementary counting observation. Mark $m$ integers
in an interval. There are at most $8m$ starting positions $s$ for which
some subinterval $[s,s+h)$ contains more than $h/8$ marked integers. Choose the first such $s$, delete a witnessing interval and
continue to its right. The deleted intervals are disjoint and cover
the starting positions in question. The same argument works for
intervals $[s-h,s)$ ending at $s$, counting right endpoints in
$(s-h,s]$. We only test intervals contained in the parameter range.

We need as many elements of $\mathcal B$ as desired in distinct
cosets $Jb$. We may in addition require a constant $P$ such that
\begin{equation}\label{eq:directions}
 \gp b{b'}1,\ \gp{b^{-1}}{(b')^{-1}}1\le P\quad(b\ne b'),\qquad
 |b|>10(P+10\delta+1)\quad(b\in\mathcal B).
\end{equation}
Here $P$ may depend on the desired cardinality. To verify this, prescribe
pairwise disjoint closed neighbourhoods of distinct boundary directions
with nonempty interiors, one for each element, and likewise prescribe
disjoint neighbourhoods for the inverse directions in the compactification.
These give a bound $P$ on products between distinct neighbourhoods.
Arbitrarily long elements with any prescribed pair of directions can
be found outside a given finite union of cosets $Jb'$. Indeed, take
elements $g_l$ tending to infinity so that $J a g_l$ escapes every
finite set in $J\backslash G$ for each fixed $a\in G$. Such a sequence
exists by a diagonal choice. For finitely many $a$ and finitely many
forbidden cosets, a lazy simple random walk avoids them with probability
tending to one. On the infinite connected coset graph its symmetric
lazy operator has powers converging strongly to zero on $\ell^2$ by
the spectral theorem, since an invariant vector would be constant.
Pass to a subsequence with limits for $g_l$ and $g_l^{-1}$. By
minimality of the boundary action, fixed left and right multipliers
$a,c$ put the limits of $a g_l c$ and its inverse into the two
prescribed interiors. The cosets $J a g_l c$ still escape. This
proves \eqref{eq:directions} by finitely many choices.

Skip unless the hypotheses in (b) hold. Write $L=|U|$ and
$\gamma=[1,U]$. When possible choose $i=i(s)$ deterministically with
$d(X_i,\gamma(s))\le R$, for example the first such index.
Otherwise skip. Each $i$ occurs for at most $2R+1$ different $s$,
which gives (a). For large $N$, neither endpoint index is used.

Set $p_0=X_i$ and $a=p_0 b p_0^{-1}$. Insert precisely if all the following
tests pass, with the density tests made for every positive integer
$h$ for which the indicated interval lies in $[0,L)$.
\begin{enumerate}[label=(\roman*)]
\item In $[s-h,s)$ at most $h/8$ of the $\gamma(r)$ have distance
      greater than $R$ from $J$.
\item In $[s,s+h)$ at most $h/8$ of the $a\gamma(r)$ have distance
      at most $R+2E$ from $J$.
\item Both $\gp{p_0^{-1}}b1$ and
      $\gp{b^{-1}}{p_0^{-1}U}1$ are at most $P+2\delta$.
\end{enumerate}
The failures to find $i$ and failures of (i) cost at most $9\beta N$
positions by the counting observation. For (ii) mark, for each
coset $Jz$, those $r$ with $d(z\gamma(r),J)\le R+2E$. At each $r$
at most $Q=|B_d(1,R+2E)|$ cosets are marked by right multiplication
on $J\backslash G$. Applying the same counting observation separately
to all cosets, there are at most $8QL$ bad pairs $(s,Jz)$. For fixed
$s$ the cosets $Ja=Jb p_0^{-1}$ are distinct as $b$ varies. Thus at
most $8QK_0N$ pairs $(s,b)$ fail (ii). Test (iii) excludes at most
two $b$ per $s$ by \eqref{eq:directions} and hyperbolicity.
Since $|I_N|\ge \nu N/5$ for large $N$, taking $|\mathcal B|$
sufficiently large in terms of $Q,K_0,\nu$ proves (b).

To prove (c), suppose an insertion is made. Put $q_0=p_0 b$ and
$P'=P+2\delta$. The two products in (iii) are
$\gp 1{q_0}{p_0}$ and $\gp{p_0}Y{q_0}$. Since $d(p_0,q_0)=|b|$ is
large, the four-point inequality gives
\[
 \gp 1Y{p_0},\ \gp 1Y{q_0}\le P'+\delta .
\]
For instance $\gp{q_0}Y{p_0}\ge |b|-P'$ and we compare with
$\gp 1{q_0}{p_0}\le P'$. In particular
\[
 L\le |p_0|+|b|+d(p_0,U)-4P'-2\delta
 \le |Y|=:L'\le L+2R+|b| .
\]
Let $\eta=[1,Y]$. Since $p_0$ is within $R$ of $\gamma(s)$, we have
\[
 \gp UY1\ge s-R-P'-2\delta,\qquad
 \gp 1aY\ge L-s-R-P'-2\delta.
\]
For the second bound use $q_0=a p_0$ close to $a\gamma(s)$ on
$[a,Y]$. Thus $\eta(r)$ lies within $E$ of $\gamma(r)$ for
$r\le s-C_1$, and within $E$ of $a\gamma(r-(L'-L))$ for
$r\ge s+C_1$, by fellow travelling from the respective ends.
For example take
$C_1=\lceil 3R+2P'+4\delta+\max_{b\in\mathcal B}|b|\rceil+5$,
which is larger than $L'-L$. Also $d(p_0,\eta(s))\le C_2$
uniformly, by the first comparison a bounded distance before $s$.

Call $r$ a return time if $d(\eta(r),J)\le R+E$. Every interval
$[s-h,s)$ in range contains at least $7h/8-C_1$ return times and every
$[s,s+h)$ in range contains at most $h/8+C_1$ return times. The latter
uses (ii), since the shifted indices after the first $C_1$ positions
belong to $[s,\min(s+h,L))$. If $s<s'$ are two possible positions
for $Y$, count return times in $[s,s')$ using both bounds. This shows
$s'-s\le 8C_1/3$. Hence $s$, then $p_0$, then $b$ have boundedly
many choices, determining $U=a^{-1}Y$. Skipping adds just $U=Y$.
\end{proof}

\begin{lemma}[Covering a geodesic by sampled vertices]\label{lem:cover}
For every $R_1\ge1$ and any finite list $x_0=1,\ldots,x_m=U$ with
steps of length $d_i=d(x_{i-1},x_i)$, the number of vertices of
$[1,U]$ farther than $R=2R_1+C_X$ from this list is at most
\begin{equation}\label{eq:cover}
 C_X\left(1+\frac{\sum_i d_i}{R_1}
                  +\sum_{d_i>R_1} d_i\right).
\end{equation}
\end{lemma}
\begin{proof}
Keep steps longer than $R_1$ separately. Group consecutive shorter
steps greedily until their total length first reaches $R_1$ or their
run ends. This gives $O(1+\sum_i d_i/R_1)$ blocks, including the
long steps, with short blocks of length at most $2R_1$.
Use the coordinate $r(x)=\gp xU1$ along $[1,U]$. It is
$1$-Lipschitz. The intervals between successive block endpoint
coordinates cover $[0,|U|]$. For a block with endpoints $u,v$,
all but boundedly many integer parameters between $r(u),r(v)$
correspond to points uniformly close to $[u,v]$. Indeed if
$r(u)<r(v)$ and $t$ is between them away from the ends then
$\gp uv1=r(u)+O(\delta)$, $\gp u{\gamma(t)}1=r(u)+O(\delta)$
and $\gp v{\gamma(t)}1=t+O(\delta)$ for $\gamma=[1,U]$.
Thus $\gp uv{\gamma(t)}=O(\delta)$. The short blocks therefore
miss at most a bounded number each, and the interval of a long step
has length at most its step length. This proves \eqref{eq:cover}.
\end{proof}

\subsection{Iterating the coset action}

We cannot in general iterate $\phi$ on $H$, since $\phi(H)$ need
not be contained in $H$. We therefore record the right
coset before and after each step. The part of the displacement
remaining after this change of representatives belongs to $H$, and
we can apply $\phi$ to it. Iterating this procedure gives the following
sequence of finite $G$-sets and cocycles.
Put $T=H\backslash G$, with a representative $\tau(t)$ for each
$t\in T$. For the right action of $G$ on $T$ put
\[
 a(t,g)=\phi\big(\tau(t)g\tau(tg)^{-1}\big)\in J .
\]
Thus $a(t,gh)=a(t,g)a(tg,h)$ and, given $t$, the pair $(tg,a(t,g))$
determines $g$. Write $S_j=T^j$, with $S_0$ a singleton. Define right
actions and cocycles recursively by $a_0(*,g)=g$ and
\begin{align*}
 (s,t)\cdot g&=(s\cdot g,\ t a_{j-1}(s,g)),\\
 a_j((s,t),g)&=a(t,a_{j-1}(s,g))
      \qquad (s\in S_{j-1},\ t\in T).
\end{align*}
For fixed $u\in S_j$, the pair $(u\cdot g,a_j(u,g))$ determines $g$.
In particular $G$ acts freely on $S_j\times G$ by
$(u,z)\cdot g=(u\cdot g,z a_j(u,g))$.

For a function $c:S_j\to G$ write
\[
 a_j^c(u,g)=c(u)^{-1}a_j(u,g)c(u\cdot g),\qquad
 L_j(c)=\mathbb E_u\sum_{\sigma\in S}|a_j^c(u,\sigma)| ,
\]
where $S$ is the original generating set and $u$ is uniform on $S_j$.
Uniformity is preserved by every step. Thus
$\mathbb E_u|a_j^c(u,g)|\le L_j(c)|g|$.

\begin{lemma}\label{lem:states}
There exist $c_j:S_j\to G$, with $c_0=1$, such that $L_j(c_j)\le L$
for a constant $L$ independent of $j$, and even
\begin{equation}\label{eq:state-moment}
 \mathbb E_u\sum_{\sigma\in S}|a_j^{c_j}(u,\sigma)|^p\le L^p .
\end{equation}
For any $c,c':S_j\to G$,
\begin{equation}\label{eq:compare-states}
 \mathbb E_u d(c(u),c'(u))\lesssim 1+L_j(c)+L_j(c').
\end{equation}
\end{lemma}
\begin{proof}
In each orbit take $u_0$ with stabilizer $K$. The map
$k\mapsto a_j(u_0,k)$ on $K$ is an injection, and
\[
 F(g)=a_j(u_0,g)c(u_0\cdot g)
\]
parametrizes exactly the equivariant maps for that injection as $c$
varies on the orbit. The edge length at $(g,g\sigma)$ is
$|a_j^c(u_0\cdot g,\sigma)|$. Apply \eqref{eq:moment} and the
comparison in \cref{prop:compare} orbit by orbit with the weights of
their sizes. For the first moment use H\"older and enlarge $L$ if necessary.
The comparison requires only hyperbolicity and nonamenability.
\end{proof}

The representatives $c_j$ give uniform moment estimates at all levels.
For \cref{lem:read} we also need the lifted path at level $j$ to take
values in $J$. For this purpose we introduce a second choice of
representatives, for $j\ge1$,
\[
 e_j(s,t)=a(t,c_{j-1}(s))\in J,\qquad (s,t)\in S_{j-1}\times T .
\]
The cocycle identity gives
\begin{equation}\label{eq:ej}
 a_j^{e_j}((s,t),g)=
 a\big(t c_{j-1}(s),\,a_{j-1}^{c_{j-1}}(s,g)\big).
\end{equation}
Since $|a(t,g)|\le C_\phi|g|$ for the fixed one-step cocycle, the
$L_j(e_j)$ are uniformly bounded and
$\mathbb E d(e_j,c_j)\le C$ by \eqref{eq:compare-states}. The bound
\eqref{eq:state-moment} also holds for $e_j$ with a new constant
by \eqref{eq:ej}. Here constants may depend on the single fixed
injection $\phi$, independently of the number of levels.

\subsection{The cost of a step at a higher level}
A step at level zero is a group element $g$. Its lift from $u\in S_j$
updates the state to $u\cdot g$ and outputs $a_j(u,g)$. A path has
raw output equal to the product of its successive outputs. In
coordinates $c$ its output is instead $c(u)^{-1}$ times that product
times $c(u')$, where $u,u'$ are the initial and final states. This
change telescopes under concatenation.

For fixed $b\in G$, an insertion at level $i\ge1$ leaves its state $v\in S_i$ fixed
and has raw output
\[
 m_i(v)=e_i(v)b e_i(v)^{-1}.
\]
At any level $j=i+k$ above it, write the state as $(v,w)\in S_i\times S_k$.
The insertion sends $w$ to $w\cdot m_i(v)$ and has raw output
$a_k(w,m_i(v))$. These rules are compatible under successive lifts.
Each step, with its label, acts by a permutation on $S_j\times G$
and by a permutation on $S_j$.

\begin{lemma}\label{lem:cost}
At every level $j\ge i$, the expected length of an insertion at level
$i$ in coordinates $c_j$, starting from a uniform state, is bounded
by a constant $C_b$ independent of $i,j$. The same holds in
coordinates $e_j$.
\end{lemma}
\begin{proof}
Use the alternative coordinates on $S_j=S_i\times S_k$ given by
\[
 C(v,w)=a_k(w,e_i(v))c_k(w\cdot e_i(v)).
\]
As in \eqref{eq:ej}, for a base step $g$ the output in these
coordinates is
$a_k^{c_k}(w\cdot e_i(v),a_i^{e_i}(v,g))$.
Conditional on $v$, the new upper state $w\cdot e_i(v)$ is uniform.
Hence $L_j(C)\le L L_i(e_i)$, which is bounded. For the insertion
the output in these same coordinates is exactly
$a_k^{c_k}(w\cdot e_i(v),b)$, of expected length at most $L|b|$.
Changing coordinates from $C$ to $c_j$ costs a bounded amount in
expectation at both ends by \eqref{eq:compare-states} and invariance
of the uniform law. The same comparison applies to $e_j$ since
$L_j(e_j)$ is uniformly bounded.
\end{proof}

\subsection{The choice of insertion times}

Take independent steps $g_1,\ldots,g_N$ of the symmetric lazy simple
random walk on $G$. Its operator on $\ell^2(G)$ has norm $\rho<1$
by nonamenability. Indeed apply the edge isoperimetric inequality
to level sets of $|u|^2$ for finitely supported $u$. Cauchy--Schwarz
gives $\|u\|_2^2\lesssim\sum_{(x,y)\in\E_1}|u(x)-u(y)|^2$, and
the lazy operator is positive semidefinite. Take $v>0$ with $|B_d(1,r)|\le C e^{vr}$, and
fix $\nu\in(0,1)$ so small that $\rho e^{v\nu}<1$. Let
$n=\lfloor\epsilon N\rfloor$, where $\epsilon>0$ will be fixed
after all the constants in \cref{lem:read}. Start at a uniform state
in $S_n$, independently of the steps. Each level $j=1,\ldots,n$ gets
its own independent random pair $(s,b)$ from \cref{lem:read}. We
specify $K_0$ and $R$ below.

At level zero take the base walk. Having constructed the entire level
$j-1$ path, lift it to level $j$ without yet inserting anything at
level $j$. Only the first $j$ initial state coordinates are needed.
Write $Z_{j-1,l}$ for its \emph{lower} output through time $l$ in
coordinates $c_{j-1}$, including all insertions at times $\le l$
from levels $\le j-1$. Write $Z_{j-1}=Z_{j-1,N}$. If $(u,t)$ is
the initial state in $S_{j-1}\times T$, the list of lifted prefix
outputs in coordinates $e_j$ is
\begin{equation}\label{eq:prefix}
 X_l=a(t_*,Z_{j-1,l})\in J,\qquad
 t_*=t c_{j-1}(u),\qquad 0\le l\le N .
\end{equation}
Indeed any lower path taking $u$ to $u'$ with raw output $W$
lifts with raw output $a(t,W)$ and ends at $(u',tW)$. Changing by
$e_j$ gives $a(t_*,c_{j-1}(u)^{-1}W c_{j-1}(u'))$.

Apply \cref{lem:read} to this list. If the rule inserts at time $i$,
place the level $j$ insertion after all lower insertions at that time.
It does not change the state at level $j$, and its output in coordinates
$e_j$ is precisely $b$. Thus the final output in these coordinates is
the $Y$ of \eqref{eq:insert}, or $U=X_N$ when skipped. This defines the
level $j$ path. Write $Z_{j,l}$ and $Z_j$ for its outputs in coordinates
$c_j$ as above. All insertions at a given time occur in increasing
order of their levels after that time's base step.

\smallskip\noindent\emph{Uniformity of states.}
The insertion time depends on the entire path at the preceding
level. Thus we have to verify that the estimates for a uniformly
chosen state still apply.
Even conditional on all base steps and all the random pairs $(s,b)$
used as inputs to the rules, the state at any fixed time, including
any fixed stage within that time, is uniform. Indeed its $i$-th
coordinate is the initial $i$-th coordinate right multiplied by the
raw output of the lower path through that stage. This multiplier
depends only on the initial coordinates strictly below $i$. This is
a triangular bijection of the initial state set. The same observation
shows that, after fixing all initial coordinates through level $i$,
the higher coordinates at a fixed stage are still uniform. This
argument conditions on the random pairs, not on the resulting list
of actual insertions.

Consequently the expected $p$-th power of the length of any base step
in $c_j$ or $e_j$ coordinates is at most a constant $M$ independent
of the insertion rule, by \eqref{eq:state-moment} and \eqref{eq:ej}.
Also, the expected length contributed by any one lower level's
insertion, with contribution zero if no insertion is made, is at most
\begin{equation}\label{eq:costadapt}
 M_1=A_0\max_{b\in\mathcal B} C_b .
\end{equation}
To verify this, fix the lower level $i$. At a specified time $l$,
the first $i$ coordinates just before that insertion opportunity
depend only on the base steps, the first $i$ initial coordinates and
the random pairs strictly below $i$. Conditional on those data, using
a specified $(l,b)$ has probability at most $A_0/(N|\mathcal B|)$.
Even with this choice fixed, the upper coordinates at that stage
are uniform, by the preceding triangular bijection. Average the cost
for fixed $l,b$ over those upper coordinates, bound the probability
by the indicated constant, and then average over the first $i$
coordinates, which were uniform before conditioning on the choice.
\Cref{lem:cost} applies. Summing over $l,b$ proves \eqref{eq:costadapt}.
In particular
\begin{equation}\label{eq:cost-total}
 \mathbb E|Z_j|\le M^{1/p}N+M_1j.
\end{equation}

\subsection{Progress and coverage before each insertion}
We show that the hypothesis of \cref{lem:read}(b) holds with probability
at least $1/2$, uniformly in $j\le n$, for suitable fixed constants
and all large $N$.

\smallskip\noindent\emph{Lower bound on $|U|$.}
First freeze a deterministic schedule of times and labels, or skips,
for the $j-1$ lower levels. On $\ell^2(S_j\times G)$ each random
base step has operator norm $\rho$ because the action is free and
thus a union of regular actions. Each fixed insertion is a permutation,
and changing coordinates to $e_j$ conjugates these operators by a
permutation. Starting with a uniform state, the probability of a given
output $g$ in these coordinates is the matrix coefficient between the
normalized indicators of $S_j\times\{1\}$ and $S_j\times\{g\}$.
It is therefore at most $\rho^N$.

For the actual adaptive choices, conditional on the entire base walk
and the initial state, a specified schedule with $m$ insertions has
probability at most $(A_0/(N|\mathcal B|))^m$. Indeed expose the random
pairs in increasing order and use \cref{lem:read}(a) at every specified
insertion, bounding the probability of a skip by one. Given the schedule,
the output is a deterministic function of the base walk and initial
state. Multiply the indicator of the desired output for the frozen
schedule by this probability bound \emph{before} averaging the walk
and the initial state. Summing over all schedules gives
\begin{equation}\label{eq:heat}
 \Pr[|U|<\nu N]\le C e^{v\nu N}\rho^N(1+A_0)^{j-1}.
\end{equation}
In particular we need no independence of the walk from the actual
schedule.

\smallskip\noindent\emph{Upper bound and coverage.}
For the list in \eqref{eq:prefix} put $d_l=d(X_{l-1},X_l)$.
Write $B_l$ for the length of the corresponding lifted base step
and $D_l$ for the sum of the lengths of the lower insertions at time
$l$, all in coordinates $e_j$. Then $d_l\le B_l+D_l$ and
\[
 \mathbb E\sum_l d_l\le M^{1/p}N+M_1 n,\qquad
 \mathbb E\sum_{d_l>R_1}d_l
 \le 2M N (R_1/2)^{1-p}+2M_1 n.
\]
For the second bound use
$d_l\one_{\{d_l>R_1\}}\le 2B_l\one_{\{B_l>R_1/2\}}+2D_l$.
This is where the exponent $p>1$ enters. A bound on the sum of
the lengths alone allows a few long steps to account for a fixed
proportion of the length. The factor $(R_1/2)^{1-p}$ makes their
expected contribution arbitrarily small compared with $N$.

Here is the order of choices. First choose $K_0$ so large that
$(M^{1/p}+1)/K_0<1/8$. Next take $R_1$ so large that
\[
 C_X\left((M^{1/p}+1)/R_1+2M(R_1/2)^{1-p}\right)<\beta/32 .
\]
Use $R=2R_1+C_X$ in \cref{lem:read}, which fixes $\mathcal B,A_0$
and then $M_1$. Finally choose $\epsilon>0$ so small that
\[
 \rho e^{v\nu}(1+A_0)^\epsilon<1,\quad
 M_1\epsilon\le1,\quad 2 C_X M_1\epsilon<\beta/32 .
\]
For large $N$ the bound in \eqref{eq:heat} is below $1/8$.
By Markov's inequality the probability that $|U|>K_0 N$ is below
$1/8$. By \cref{lem:cover} the expected number of vertices missed
at radius $R$ is below $\beta N/8$, so that the probability of
missing more than $\beta N$ is below $1/8$. This proves the required
claim, and the unconditional probability of insertion at each level
is at least $1/4$.

\subsection{The entropy estimate}

There are two estimates to prove. The conditional entropy of the new
endpoint given the old one is bounded below by $c\log N-O(1)$. Conversely, given the new endpoint we lose
only a bounded amount of information about the old one. Write
$\mathsf H$ for Shannon entropy, using natural logarithms. For any
group-valued random variable $W$ and $\lambda>\Ent(d)$ we have
\begin{equation}\label{eq:entropy-upper}
 \mathsf H(W)\le\lambda\,\mathbb E|W|+
                       \log\sum_{g\in G}e^{-\lambda |g|},
\end{equation}
by comparison with the probability law proportional to
$e^{-\lambda |g|}$. In particular \eqref{eq:cost-total} gives
$\mathsf H(Z_n)=O(N+n)$.

At level $j$, let $\mathcal P$ consist of the base walk, the initial
state and the random pairs of all lower levels. These data determine
$Z_{j-1}$ and the list in \eqref{eq:prefix}. The new $s$ is uniform
independently of $\mathcal P$. Given $Y$ and the success indicator,
the number of possibilities for $s$ on success is bounded by
\cref{lem:read}(c), while on failure it is at most $|I_N|$. Hence,
bounding the entropy of the indicator by $\log 2$,
\begin{align*}
 \mathsf H(Y\mid Z_{j-1})
 &\ge\mathsf H(Y\mid\mathcal P)
 \ge\mathsf H(s\mid\mathcal P)-\mathsf H(s\mid Y,\mathcal P)\\
 &\ge \tfrac14\log N-O(1).
\end{align*}
Conversely $Y$ leaves only boundedly many possibilities for $U$ by
\cref{lem:read}(c). Since $U=a(t_*,Z_{j-1})$, choosing $t_*$ and
$t_*Z_{j-1}$ leaves at most one $Z_{j-1}$ by injectivity. Thus
$\mathsf H(Z_{j-1}\mid Y)\le\log(C_0' |T|^2)$.

Finally $Y$ differs from $Z_j$ by left and right factors of uniformly
bounded expected length. They compare $e_j$ with $c_j$ at the initial
and final states, both uniform by the triangular bijection. Use
\eqref{eq:compare-states} and \eqref{eq:entropy-upper} to bound the
entropies of the two factors. The entropy chain rule yields
\[
 \mathsf H(Z_j)\ge\mathsf H(Y)-O(1)
   \ge \mathsf H(Z_{j-1})+\tfrac14\log N-O(1).
\]
All constants are now fixed independently of $N,j$. Summing to
$n=\lfloor\epsilon N\rfloor$ contradicts $\mathsf H(Z_n)=O(N+n)$
as $N\to\infty$. This proves \cref{thm:sn} and hence completes the proof of
\cref{thm:main}.
\hfill$\square$

\section*{AI disclosure}
ChatGPT assisted in developing the arguments and preparing the text
of this addendum.


\begin{thebibliography}{MMS04}
\bibitem[BL18]{BL}
B. Beeker and N. Lazarovich,
\href{https://msp.org/gt/2018/22-1/gt-v22-n1-p08-p.pdf}{Detecting sphere boundaries of hyperbolic groups},
\emph{Geom. Topol.} \textbf{22} (2018), 439--470.
\bibitem[Bow98]{Bow}
B. H. Bowditch,
\href{https://warwick.ac.uk/fac/sci/maths/people/staff/brian_bowditch/bhb-cutpoints.pdf}{Cut points and canonical splittings of hyperbolic groups},
\emph{Acta Math.} \textbf{180} (1998), 145--186.
\bibitem[CT25]{CT}
S. Cantrell and R. Tanaka,
\href{https://arxiv.org/abs/2104.13451}{The Manhattan curve, ergodic theory of topological flows and rigidity},
\emph{Geom. Topol.} \textbf{29} (2025), 1851--1907.
\bibitem[Hao23]{Hao}
Y. Hao,
\href{https://arxiv.org/abs/2312.09019}{Marked length spectra of Gromov hyperbolic space},
arXiv:2312.09019 (2023).
\bibitem[KB02]{KBH}
I. Kapovich and N. Benakli,
\href{https://arxiv.org/abs/math/0202286}{Boundaries of hyperbolic groups},
\emph{Contemp. Math.} \textbf{296} (2002), 39--93.
\bibitem[Laz25]{Laz}
N. Lazarovich,
\href{https://doi.org/10.4171/JEMS/1618}{Finite index rigidity of hyperbolic groups},
\emph{J. Eur. Math. Soc.} (2025), published online first.
\bibitem[LKM26]{LKM}
N. Lazarovich, Suraj Krishna M S and M. Mj,
\href{https://arxiv.org/abs/2606.27085v1}{Average distortion of commensurators of hyperbolic groups},
arXiv:2606.27085v1 (2026).
\bibitem[Min01]{Min}
I. Mineyev,
\href{https://mineyev.web.illinois.edu/art/sh.pdf}{Straightening and bounded cohomology of hyperbolic groups},
\emph{Geom. Funct. Anal.} \textbf{11} (2001), 807--839.
\bibitem[MMS04]{MMS}
I. Mineyev, N. Monod and Y. Shalom,
\href{https://arxiv.org/abs/math/0304278}{Ideal bicombings for hyperbolic groups and applications},
\emph{Topology} \textbf{43} (2004), 1319--1344.
\bibitem[SW21]{SW}
E. Stark and D. J. Woodhouse,
\href{https://arxiv.org/abs/1812.07799}{Hyperbolic groups that are not commensurably co-Hopfian},
\emph{Int. Math. Res. Not.} \textbf{2021} (2021), 579--595.
\end{thebibliography}
\end{document}